\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},
colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Sampling with independent subbatches},
pdfsubject={Stochastic access, joint randomization and learned prediction}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\TV}{d_{\rm TV}}

\newcommand{\Bin}{\operatorname{Bin}}

\newcommand{\kl}{\operatorname{kl}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\dd}{\mathop{\rm d}\nolimits}

\newcommand{\rad}{\mathcal C}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\cP}{\mathcal P}

\newcommand{\Pol}{\operatorname{poly}}

\newcommand{\cost}{\mathsf I}

\newcommand{\price}{\Psi}

\newcommand{\st}{\mathsf S}
\newcommand{\emp}{\mathsf E}
\newcommand{\ff}{\mathsf F}

\newcommand{\hs}{\widehat\theta}

\newcommand{\Ham}{\operatorname{Ham}}

\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Sampling with independent subbatches\par}
\vspace{.47em}
{\large What the last answer in a batch can reveal\par}
\vspace{.58em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}
\begin{abstract}
A masked model returns one binary draw at every hidden position. Can dependence across calls matter if deleting \emph{any single answer} from the batch leaves exactly the independent law? We construct a family of full-support laws on $n$ signs whose true conditional probabilities are uniformly bounded away from zero and one. To generate a sample in one parallel round at fixed total variation error, independent sampling needs $\Theta(\epsilon^{-2})$ calls, while a joint sampler needs $\Theta(\epsilon^{-1})$. Here $\epsilon$ is exponentially small in $n$. We prove matching bounds under partial randomization. If sites use independent private noise given one shared variable, reducing its allowed entropy from $n-1$ to $n-2$ bits per batch erases the improved exponent. The parameters are learnable from logarithmically many complete words. A second construction requires no small marginal signal. For fitted predictors we derive an all-rounds cost from the training contexts, kernel decay and response law. A coherent mixture model exhibits a competition between searching for a rare component and detecting its weak marginal effects. Neural tests show gains and reversals. On handwritten digits, a different construction retaining pairwise independence improves estimation, but unrestricted stratification performs better. Identity controls give a simulation at the same adaptive depth. A four-letter example limits the binary shared-state conclusion.
\end{abstract}

\section{What does a sampled answer reveal?}
A service may promise independent draws to users who inspect only
part of a batch. What can a decoder learn if it sees the entire
batch? We study the resulting statistical experiment for parallel
generation. A central sampler can often avoid this interface
altogether. The restriction matters when a separate client sees
sampled answers and an auditor tests proper subbatches.

\smallhead{A first comparison.}
A small change in probability can be hard to detect from independent observations. For example, deciding the sign of a small shift away from a fair coin usually takes a number of flips proportional to the inverse square of the shift. If the coin can be compared with a fair coin using a common uniform threshold, one disagreement settles the sign. The expected number of comparisons is now proportional to the inverse first power. This is a classical application of common random numbers \cite{crn}.

Consider a stronger constraint. A serving rule must produce exactly the same answers in law as independent simulation for every proper subset of a batch, including all the output positions in that subset. This rules out the preceding two-call comparison whenever the batch has more than two calls. We ask whether such a rule can nevertheless attain the lower cost. A second issue is that the sampler does not know in advance which input will produce a detectable shift.

\smallhead{The strongest independence constraint.}
In Section~\ref{sec:exact}, the predictor is exactly correct on every input, including those chosen by an arbitrary algorithm. Theorem~\ref{thm:array} gives a pair of services agreeing on any $n^2-n$ replies from $n$ calls on $n$ symbols. Theorem~\ref{thm:last} pushes this to $n^2-1$ by adding a weak marginal bias. If a decoder inspects one fewer answer in every panel, even adaptively, its entire observation law reverts to that of independent sampling. The difference lies in a single term of the joint probability tensor. The parity construction is classical. The central question is what it costs to generate from the underlying target when every partial input is available.

\smallhead{The cost of coordinating processors.}
Theorem~\ref{thm:latent} makes this constraint quantitative.
With $K$ processors and conditionally independent private draws,
a common variable with $2^{K-1}$ possible values suffices for the
faster exponent. Removing one state, or imposing an entropy budget
one bit below $K-1$, restores the slower exponent in this example.
This charges common randomness per panel. The centralized parity
rule itself needs only linear work in the number of entries.
Section~\ref{sec:limits} explains why the one-state conclusion
changes with the alphabet.

\begin{table}[ht]
\centering\small
\caption{Which observation changes the cost? The first two rows use the
exact triple model with $\epsilon=\sqrt{G_2}$ and one round. The next
four give $\log Q_t$ up to $O(\log n)$ for the fitted model with
polynomial panel size $B$. Put $b=r k_t$ and
$c_j=-\log((1+\rho^j)/2)$. The final row concerns an estimation
experiment with weaker independence.}
\label{tab:guide}
\begin{tabular}{@{}p{.50\linewidth}p{.45\linewidth}@{}}
\toprule
Observation contract & Cost or guarantee\\
\midrule
Last entry, independent & $\Theta(1/(B\epsilon^2))$ panels\\
Last entry, full parity & $\Theta(1/(B\epsilon))$ panels\\
Sitewise, fixed refresh $\nu>0$ & $bc_2$\\
Sitewise, $\nu=e^{-\alpha b}$ & $b\price(\alpha)$, reaching $bc_1$\\
Fixed $0<\nu<1$, $K-1$ auxiliary checks & $b\price(\lambda\log 2)$ if $K-1=\lambda b+O(1)$\\
Biased detector, no refresh & $\min\{bc_2,bc_1+(B-2)\log(1/p)\}$\\
Pairwise independence only & Proposition~\ref{prop:median} estimates a threshold\\
\bottomrule
\end{tabular}
\end{table}

\smallhead{A training example.}
Take groups arranged around a circle. In each group there are $r$ unknown sign relations. Each relation is trained in two contexts, one for each neighbor. In a single parallel round a sampler can propose all the neighbor values it wants, but only a good guess yields a strong bias. For the model below with $\rho=1/2$, the number of calls needed to produce a draw to fixed accuracy satisfies
\[
 \log Q_{\rm independent}=r\log(8/5)+O(\log n),\qquad
 \log Q_{\rm coupled}=r\log(4/3)+O(\log n)
\]
for a fixed number of groups and batch size at most polynomial in the word length $n$. For example, the batch size can be $n$ itself. Dropping \emph{any one} of the $n$ calls from each batch makes its law identical to that of independent sampling on those calls. A sampler can also submit several independently randomized batches per round. We charge for all their calls.

\smallhead{How the effect arises.}
The useful statistic is a signed comparison between one response and a baseline computed from the rest of a batch. For a weak reply of magnitude $x$ its second moment can be of order $x$, even though for $B\ge3$ all pairwise correlations across calls vanish. In the fitted example the graph determines how many products an input has to guess. The variation of the resulting signal across guesses determines a second cost. A good decoder trades the rarity of a useful input against the number of repeated measurements needed there. A converse controls both costs simultaneously for arbitrary adaptive algorithms.

The observation law is part of the problem. The user of the model can submit partial words and read sampled signs. It cannot choose the realized random seeds, observe the uniforms, inspect weights or ask for logits. The coupling is implemented by the sampler serving the model. In the fitted family, exact unrounded probabilities permit recovery in one call. We make no claim that a server with unrestricted access to its own coefficients should generate by sampling from itself.

The precise assumptions for each row of Table~\ref{tab:guide} appear with its result.
The order-versus-bias law for $k$ independent slots out of $m+1$
is stated separately in Section~\ref{sec:limits}. The mixture in
Appendix~\ref{sec:mix} is a secondary application with a different target.

\section{A batch with one joint interaction}\label{sec:panels}
Call $B\ge2$ simultaneous queries a \emph{panel}. At one output site write $m_j\in[-1,1]$ for the signed mean requested by query $j$. A uniform threshold $U_j$ returns $Y_j=+1$ if $U_j<(1+m_j)/2$ and $-1$ otherwise. The means are parameters of the experiment and are not revealed. Sites at which a query has no hidden symbol simply drop their corresponding answer.

\smallhead{Local randomization.}
For each site independently and each new panel, with probability $1-\nu$ draw the $B$ upper-half indicators $1\{U_j\ge1/2\}$ uniformly among the strings of even parity. With probability $\nu$ draw them independently. Here $0\le\nu\le1$ is public and the branch taken is hidden. In both cases use independent uniform locations within the chosen halves. Equivalently draw the first $B-1$ bits fairly and draw the last as their parity in the first branch. We call the second branch a refresh. Every strict subset of the $B$ thresholds consists of independent uniforms. Across sites the whole vectors in any strict subpanel thus have the independent law for their respective queries. This marginal statement also controls an adaptive inspection
that stops strictly before the last call. Fix the auditor's coins.
Each possible inspection transcript fixes a proper subset and the
answers on that subset, with the next inspected index determined
by past inspected answers alone. Its probability is therefore the
same under both services. The argument also applies to individual
entries when every proper entry subset is independent. Selecting
a subset after examining unreported answers has no such guarantee.

This construction of dependent uniforms is classical. Binary parity examples and the corresponding extension to continuous uniform margins appear in the literature on limited independence and copulas \cite{nat,kbt,blier}. Our question is how the dependence affects the cost of an adaptive statistical task.

\begin{lemma}[A calibrated comparison]\label{lem:panel}
At a single site, for every $y\in\{-1,1\}^B$,
\begin{equation}\label{eq:pmf}
 p_m(y)=2^{-B}\left(\prod_{j=1}^B(1+y_jm_j)
          +(1-\nu)\prod_{j=1}^B y_j(1-|m_j|)\right).
\end{equation}
If the first $B-1$ queries have mean zero and the last has mean $m$, then
\[
 D=\frac{Y_B-\prod_{j<B}Y_j}{2}\in\{-1,0,1\},\qquad
 \E D=\frac m2,\qquad \E D^2=\frac{\nu+(1-\nu)|m|}{2}.
\]
In particular at $\nu=0$, any nonzero $D$ has the sign of $m$.
\end{lemma}
\begin{proof}
Let $Z_j=+1$ on the lower half and $-1$ on the upper half. Its vector has density $1+(1-\nu)\prod_j Z_j$ relative to fair independent signs. Within each half the mean of $Y_j$ is $m_j+(1-|m_j|)Z_j$. Expanding the two terms of the density under independent signs gives \eqref{eq:pmf}. The controls have mean-zero product. Squaring $D$ and taking the expectation of the full product gives the formula. At zero refresh, the mean and absolute first moment of $D$ agree in absolute value.
\end{proof}

Write $H^2(P,Q)=\sum_y(\sqrt{P(y)}-\sqrt{Q(y)})^2$ and
\[
      J_\nu(x)=\frac{x^2}{\nu+x}\quad(x\ge0),\qquad J_\nu(0)=0.
\]
The following two bounds explain why a single statistic suffices for the rate, even though a full panel may reveal more.

\begin{lemma}[Sensitivity of a panel]\label{lem:hell}
For the calibrated comparison the squared Hellinger distance between the laws of $D$ at $m$ and at zero is at least $J_\nu(|m|)/8$. For vectors of means $m,m'$ with all magnitudes at most $\mu<1$,
\begin{equation}\label{eq:panelupper}
       H^2(p_m,p_{m'})\le C_\mu B\sum_{i=1}^B J_\nu(|m_i-m'_i|).
\end{equation}
The latter bound still applies if some answers are omitted in both experiments.
\end{lemma}
\begin{proof}
For any statistic $D$, Cauchy--Schwarz gives
$(\E_P D-\E_Q D)^2\le 2H^2(P,Q)(\E_P D^2+\E_Q D^2)$.
Apply Lemma~\ref{lem:panel}. For the upper bound change one mean at a time. The other $B-1$ outputs have the same product law in both mixture branches. Conditional on them, the remaining threshold has a density between $\nu$ and $2$ on the unit interval. The conditional Bernoulli probability therefore changes by at most $\Delta=|m_i-m'_i|$, and each outcome has probability at least $\nu(1-\mu)/2$. Twice TV bounds squared Hellinger by $2\Delta$. For $\nu>0$ the chi-squared divergence bounds it by $C_\mu\Delta^2/\nu$. Taking the better estimate and averaging over the unchanged marginal gives $C_\mu J_\nu(\Delta)$, including $\nu=0$. The triangle inequality for $H$ and Cauchy--Schwarz give \eqref{eq:panelupper}. Marginalization contracts the distance.
\end{proof}

\smallhead{The panel-size factor can matter.}
For fixed $0<\nu<1$ and $B\ge3$, set $c=1-\nu$. As $m\downarrow0$,
\begin{equation}\label{eq:ratio}
     \frac{H^2(p_{m\mathbf 1},p_0)}{B J_\nu(m)}
                 \longrightarrow\frac{1+c^2B}{4(2-\nu)} .
\end{equation}
Indeed, writing $Z=\prod y_i$ and $S=\sum y_i$, the right derivative of $2^Bp_{m\mathbf1}$ at zero is $S-cBZ$, with initial value $1+cZ$. The leading coefficient of squared Hellinger is the uniform-sign average of $(S-cBZ)^2/(4(1+cZ))$. Use $(1+cZ)^{-1}=(1-cZ)/(1-c^2)$ and $\E[ZS^2]=\E[ZS]=0$ for $B\ge3$. This also shows why pairwise variance computations alone miss the full statistical effect.

\subsection{A finite experiment for any response alphabet}\label{sec:criterion}
Here is one way to formulate the decision problem independently of
the examples. Fix finite parameter, action, response and target
alphabets. For parameter $\theta\in\Theta$ let $P_\theta$ be the
target and let the known response kernel specify the law of the
whole list of answers given the action list and the history.
Queries in a round are chosen together. Allow $Q$ panels per round
and $t$ rounds. A deterministic tree $\tau$ chooses lists using
earlier rounds and assigns a target symbol to each leaf. Write
$L_\theta^\tau$ for its output law, computed by multiplying the
transition probabilities along the paths and summing over leaves.

\smallhead{A finite criterion and an affinity bound.}
The exact minimax sampling error is the linear program value
\[
  \min_{\lambda\ \mathrm{probability\ on\ trees}}
  \ \max_{\theta,E}
  \left|\sum_\tau\lambda_\tau L_\theta^\tau(E)-P_\theta(E)\right|,
\]
where $E$ ranges over target events. Indeed, fixing all private
coins before any answers arrive gives a deterministic tree.
Conversely, drawing one tree implements its mixture. The maximum
is TV, and a single epigraph variable bounds both signed errors for
each pair $(\theta,E)$.

For a more interpretable comparison let $M_t(Q)$ minimize over
randomized probing trees the largest pairwise affinity of their
transcripts for distinct parameters. Include the selected tree in
the transcript. For each fixed tree and pair, start at terminal
value one. At a node with conditional response probabilities $p_y$
and $q_y$ under the two parameters and child values $A_y$, assign
the value $\sum_y\sqrt{p_yq_y}A_y$. Expansion gives the affinity at
the root. Average over the selected tree. In particular, for one
round with independent panels the fixed-list affinity is the product
of the individual panel affinities. The law of the \emph{whole}
panel enters each factor.

If pairwise target TV distances are at least $\Delta>2\eta$,
sampling to error $\eta$ requires
$M_t(Q)\le\sqrt{1-(\Delta-2\eta)^2}$ by data processing, the
triangle inequality and $\TV\le\sqrt{1-\mathrm{affinity}^2}$.
Conversely, suppose $M_t(Q)\le a<1$ and independent executions
can be run side by side with fresh randomness. For $|\Theta|\ge2$
and $0<\eta<1$, use $u$ copies with
$(|\Theta|-1)a^u\le\eta$. Maximum likelihood on the transcripts
makes error at most $\eta$. Indeed for each competing parameter
the chance that its likelihood is at least the true likelihood is
bounded by the corresponding affinity to power $u$. Simulate the
target of the selected parameter. Coupling on correct selection
gives TV error at most $\eta$ with $uQ$ panels per round at the same
depth. Thus at fixed positive separation margin the constant-affinity
criterion costs at most a logarithmic repetition factor.

These are finite decision principles, with potentially enormous
trees. Identification can waste information when targets nearly
coincide. In Section~\ref{sec:exact} the separated pair of signs at
a fixed orientation gives the necessary test. In the fitted example
we compare the actual law with a simulated law at a common history,
then construct an explicit decoder. That analysis also treats training
uncertainty, which an independent repetition of a fixed fitted
channel cannot remove.

\section{Exact conditionals of the law to be generated}\label{sec:exact}

We start with a setting in which the model is exactly correct at \emph{every} partial word. A query specifies any subset of visible positions and arbitrary signs on them. At each hidden position we receive a binary draw from its true conditional given those visible signs. Within a call, responses at distinct positions are independent. A query does not return a joint completion. All inputs of a round are specified before seeing any answers. Computation, memory and private randomness are unrestricted. A panel contains $B$ calls with the joint randomization of Section~\ref{sec:panels}. Distinct panels are independent. Only the signs are revealed.

\subsection{Pairs with hidden orientations}
Each of $r$ pairs has one fair sign $C_i$ and one biased sign $K_i$. Their order inside the pair is an unknown parameter, independently selectable for each pair. A second unknown sign $\theta_i$ sets $\Pr(K_i=\theta_i)=1-\eta$. All $2r$ signs are independent. Denote them collectively by $X$. A final sign $Y$ has conditional mean
\begin{equation}\label{eq:gate}
    \E[Y\mid X]=\sigma\lambda\left(\prod_{i=1}^r C_i\right)g(A),
 \qquad A=\#\{i:K_i\ne\theta_i\},\quad
    g(a)=\rho^{(a-\lfloor\tau r\rfloor)_+}.
\end{equation}
Here $\sigma\in\{-1,1\}$ is unknown. Fix constants $0<\eta<\tau<1/2$, $0<\rho<1$, $1/2<\lambda<1$. The pair locations and constants are public. The law has full support. All its one-site conditional probabilities, on every partial input, are bounded away from zero and one uniformly in $r$. Indeed, relative to independent $X$ and fair $Y$, the joint density lies in $[1-\lambda,1+\lambda]$.

We measure the number of panels needed in \emph{one} round to produce a law within TV $1/4$ of the target uniformly over the hidden parameters. For $A_0\sim\Bin(r,1/2)$ put
\[
                             I=\E J_\nu(g(A_0)).
\]

\begin{theorem}[One round with a correct model]\label{thm:exact}
For all sufficiently large $r$ and uniformly in $\nu\in[0,1]$, one-round width $Q$ satisfies
\[
                          \frac{c}{B^2 I}\le Q\le\frac{C}{I}
\]
for constants depending only on $\eta,\tau,\rho,\lambda$. Two informative calls in separate adaptive panels suffice for exact sampling. Two exact probability queries suffice even in one round.
\end{theorem}

The conditional law incorporates two distinct reasons why a partial query can be uninformative. Leaving any fair sign unknown annihilates the product in \eqref{eq:gate}. Supplying a value for every sign risks a large number of wrong guesses at the biased positions. The unknown order prevents the caller from simply revealing the fair signs and leaving all biased ones hidden.

\begin{proof}
\smallhead{Two easier access models.}
From a blank call retain just the $2r$ signs of $X$. Their independent marginals give their joint law. Then ask for $Y$ conditional on that realization. With exact probability access a blank call identifies all biased positions and their preferred signs. A simultaneous call fixing all of $X$ to $+1$ reveals $\sigma$ by the sign of the conditional mean, however small.

\smallhead{Lower bound.}
Average over independent fair choices of orientations and preferred signs, collectively denoted by $\omega$. Given $\omega$, the target laws at the two values of $\sigma$ differ in TV by
\[
               \lambda \E_{A\sim\Bin(r,\eta)}g(A)=\lambda-o(1),
\]
since $\eta<\tau$. By the triangle inequality and data processing, the average TV between the two response transcripts, including private coins, must be at least $\lambda-1/2-o(1)$.

Fix one query. Call a pair incomplete if fewer than two of its positions are visible. Suppose $k$ pairs are incomplete. For an answer at $Y$, retain all pairs. For an answer at a position in pair $i$, ignore pair $i$ in the following bound. Among retained pairs let $m$ be the number of incomplete pairs and $f$ the number of full ones. Write $a$ for the mismatches on the full pairs. Unless every retained incomplete pair has its fair sign visible, the two answer distributions coincide. Otherwise the difference of signed means is at most $C_\lambda g(a)$. To verify both statements, integrate the density
$1+\sigma\lambda Y(\prod C_i)g(A)$ against the independent reference conditional on the query, with or without the answer fixed. An unobserved retained fair sign gives integral one. In the other case the perturbation has absolute value at most $\lambda g(a)$ and the conditioning denominator is at least $1-\lambda$.

Over $\omega$ the necessary orientation event has probability at most $2^{-m}$ independently of $a\sim\Bin(f,1/2)$. Since $g(a+1)\ge\rho g(a)$,
\[
 \E J_\nu(|\Delta|)\le C\,2^{-m}\E_{a\sim\Bin(f,1/2)}J_\nu(g(a))
             \le C'(1+\rho^2)^{-m}I .
\]
Indeed each additional fair mismatch trial retains at least $(1+\rho^2)/2$ of the expectation, and $r-f$ equals $m$ or $m+1$. The query has at most $1+2k$ answers and $m\ge k-1$. Exponential decay in $k$ absorbs this multiplicity. Summing over all answers of any query therefore costs at most $C'' I$ in expected $J_\nu$.

All queries are independent of $\omega$ in one round. Lemma~\ref{lem:hell} and product subadditivity over sites and panels bound expected squared Hellinger by $C QB^2 I$. Jensen's inequality and $\TV\le H$ finish the converse.

\smallhead{A nonadaptive upper bound.}
Use $O(\log r)$ blank panels, reading one call from each. The empirical means identify every biased position and its preferred sign except with probability at most $1/32$, by the fixed gap $1-2\eta$ and Hoeffding's inequality. In parallel, generate independent uniform assignments to all $2r$ positions. For each assignment request $B-1$ blank controls and the $Y$ probe at this assignment. All blank $Y$ means are zero.

After the answers arrive, use the estimated orientations and signs to compute $A$ and $\prod C_i$ for each assignment. With correct estimates, the score
\[
            Z=2D\left(\prod_i C_i\right)\frac{g(A)}{\nu+g(A)}
\]
has expectation $\sigma\lambda I$ and second moment at most $2I$ by Lemma~\ref{lem:panel}. The assignments, chosen without the estimates, have $A\sim\Bin(r,1/2)$. The sign of the sum of $C/I$ independent scores recovers $\sigma$ with error below $1/32$ for a suitable constant by Chebyshev's inequality. The cost of blank panels is absorbed because $I\le \E g(A_0)$ decays exponentially, by splitting at any fixed mismatch fraction between $\tau$ and $1/2$. Sampling privately from the recovered law completes the proof.
\end{proof}

\smallhead{An explicit exponential gap.}
Write $s=\log(1/\rho)$ and $c_j=-\log((1+\rho^j)/2)$. If $\tau<\rho^2/(1+\rho^2)$, then
\[
 \log Q=\begin{cases}
     r(c_1-s\tau)+O(\log B+1),&\nu=0,\\
     r(c_2-2s\tau)+O(\log B+1),&\text{fixed }\nu>0 .
 \end{cases}
\]
Indeed, $J_0(g)=g$ and for fixed positive refresh $J_\nu(g)$ is comparable to $g^2$. Removing the cap at one in $g^j$ gives expectation $\rho^{-j\lfloor\tau r\rfloor}e^{-rc_j}$. After tilting by this uncapped term, the mismatch count is binomial with success probability $\rho^j/(1+\rho^j)>\tau$. The cap affects an exponentially small fraction of that expectation. At $\rho=1/2,\tau=1/10$ the coefficients are about $0.2184$ and $0.3314$. Thus a dependence invisible to every proper subpanel changes an exponential cost even when the true law has no zero-probability words and no extreme conditional probabilities.

\subsection{Agreement on almost the entire array of answers}\label{sec:hidden}

Can even the \emph{complete} experiment at each output position be independent across calls, under both services? The following variant makes every position marginally fair. No auxiliary output positions are required.

Replace each pair by a triple. One secretly designated position is an independent fair sign $C_i$. The two remaining signs are $(V_i,V_iK_i)$, where $V_i$ is a fresh fair sign and $K_i$ is the same biased sign as above. All independent choices use fresh randomness between triples. Retain \eqref{eq:gate}, now reading $K_i$ as the product in the designated pair. There are $n=3r+1$ binary positions. All are fair on the blank input. This includes $Y$ by the factor $\prod C_i$. Single-site conditional probabilities are still uniformly bounded away from the endpoints, by the reference-density argument applied to the product of the triple laws and a fair $Y$.

Compare independent sampling to the following rule on $nB$ independent uniform thresholds. Let $F$ consist of \emph{every} position in the first $B-1$ calls, and just the $Y$ position in the last call. Condition the lower-half signs on $F$ to have product $+1$. The density relative to independent uniform thresholds is
\[
           1+\prod_{(i,j)\in F}\left(2\ind\{U_{ij}<1/2\}-1\right).
\]
This is a single product tensor added to the independent law. Integrating out any participating entry kills that entire term.

\begin{theorem}[An almost complete collection of marginals]\label{thm:array}
Let $\rho>1/\sqrt{3}$ and $\eta<\tau<\rho^2/(1+\rho^2)$. For any fixed queries the two services have identical distributions on \emph{every} predetermined set of at most $n(B-1)$ binary replies in a panel. This includes all positions on any $B-1$ calls, and, by the form of $F$, all $B$ calls on any proper subset of positions. Writing $G_j=\E[g(A_0)^j]$, for polynomial $B$ the optimal one-round panel counts are $\Theta(1/(BG_2))$ and $\Theta(1/G_1)$ respectively. In particular
\[
\begin{aligned}
 \log Q_{\rm independent}&=r(c_2-2s\tau)+O(\log B+1),\\
 \log Q_{\rm coupled}&=r(c_1-s\tau)+O(\log B+1).
\end{aligned}
\]
The coupled exponent is optimal among all parameter-independent threshold laws. Taking $B=n$, every selection of up to $n^2-n$ replies has the independent law. Both services admit exact sampling in two rounds with eight informative calls in eight independent panels.
\end{theorem}

\begin{proof}
Every indicated subset misses an entry of $F$, so the marginal assertion follows by integration. This remains true when some answers are absent because the queried position is visible. The assertion is for fixed subcollections, not selection based on the realized answers.

For exact sampling in two rounds, in the first round ask for all seven binary prefixes of lengths zero, one and two. In each call put the same prefix in every triple and leave $Y$ hidden. Use independent panels, with a single active call in each. Because the triples are marginally independent, the replies for the next sign of each triple have precisely their local conditional laws. Follow each triple's realized path through the seven stored contexts. This gives an exact $X$. In the second round query $Y$ given $X$. As elsewhere, if the service requires filling panels, unused entries may be padded with arbitrary inputs.

For the one-round lower bounds take the fair position of each triple uniformly and independently, and all preferred signs independently and fairly. A retained incomplete triple now has its free sign visible with probability at most $2/3$. The single-query estimate in Theorem~\ref{thm:exact} changes only by replacing $(1+\rho^2)^{-m}$ by
\[
                       \left(\frac{4}{3(1+\rho^2)}\right)^m .
\]
Indeed the full triples have independent fair product mismatches under the prior. The partial triples cannot increase the response beyond the bound using only full-triple mismatches. Since the displayed base is less than one, the factor of at most $1+3k$ answers is absorbed as before. For independent draws take $\nu=1$ in that argument. For arbitrary fixed joint threshold laws use identical thresholds at opposite $\sigma$. A response changes with probability $|\Delta|/2$. The union bound and the preceding estimate at $\nu=0$ give an average probability of any change at most $C QB\E g(A_0)$. The required TV gap proves optimality in exponent among fixed threshold laws.

For the sharper statement, when any participating response is absent the panel has independent law. Its expected squared Hellinger cost is $O(BG_2)$ by summing over calls. This applies to all panels of the independent service. When all participating responses are present the first $B-1$ calls must be blank. Their means do not change with $\sigma$. Identical thresholds and the final call's first-moment bound therefore give expected squared Hellinger at most $O(G_1)$, using $H^2\le2\TV$. Sum over independent panels. Since $G_2/G_1$ decays exponentially here, $BG_2=o(G_1)$ for polynomial $B$. This proves the sharper converses.

For attainment, identify the correlated pair and preferred sign in every triple using $O(\log r)$ independent panels for each of three choices of visible position. Set that position to $+1$ in all triples with $Y$ hidden. The partner of a visible pair member has signed mean $(1-2\eta)\theta_i$. Other hidden signs in the triple have mean zero. Uniform concentration thus identifies all parameters except $\sigma$ with arbitrarily small fixed error.

In parallel, use uniform full assignments of the $3r$ signs, so each guessed pair product is fair. For the coupled service, leave the first $B-1$ calls completely blank. Use the full assignment as the final input, requesting $Y$. The product of \emph{all} $n(B-1)$ blank replies is the lower-half sign of the final threshold at $Y$. Replacing the control product by this product gives exactly the statistic of Lemma~\ref{lem:panel} at $\nu=0$. The weighted decoder works unchanged. For the independent service use all $B$ calls for different uniform assignments, with score $Y(\prod C_i)g(A)$ of mean $\sigma\lambda G_2$ and second moment $G_2$. Thus $O(1/G_2)$ individual signals suffice. The structure identification cost is negligible for both services. The tilted-binomial evaluation following Theorem~\ref{thm:exact} gives the two exponents.
\end{proof}

For example, take $\eta=.02,\tau=.1,\rho=.65$ and $\lambda=.9$. Put $B=n$. The informative panel has exactly $n(B-1)+1$ responses. Discarding even one of them gives the independent law. The two services use identical true probabilities on every mask. Revealing these probabilities to the caller would eliminate the gap. Conversely, in this family if every collection of $nB-1$ thresholds had independent law, every panel with at least one visible input entry would have independent law. An entirely blank panel is parameter-independent under a fixed threshold mechanism. It could then be simulated privately.

\subsection{Independence after deleting any single response}\label{sec:last}

To reach the very last entry, a blank panel must contain some information. The following variation deliberately adds a weak marginal signal. It retains a strong interaction needed for generation. As above, let $G_j=\E[g(A_0)^j]$ in the triple model. Put $\epsilon=\sqrt{G_2}$ and change \eqref{eq:gate} to
\begin{equation}\label{eq:last}
    \E[Y\mid X]=\sigma\lambda\left(\prod_i C_i\right)g(A)
                         +\ind\{\sigma=+1\}\epsilon .
\end{equation}
All other aspects of the target are unchanged. For large $r$ we have $\epsilon<(1-\lambda)/2$. Thus every conditional remains bounded away from zero and one, and the two values of $\sigma$ still give target laws at TV distance $\lambda-o(1)$. The blank input gives fair means everywhere except at $Y$, whose mean is zero or $\epsilon$.

Consider mechanisms on all $N=nB$ thresholds in one panel with these restrictions. Every $N-1$ thresholds are jointly independent uniforms. The full law dominates $\nu$ times the product law. It may depend on the query list but is fixed independently of all unknown parameters and means. Different panels use independent randomization. Minimize width over this class and over decoders. The independent service corresponds to $\nu=1$.

\begin{theorem}[The last entry]\label{thm:last}
For the exact joint law \eqref{eq:last} under the assumptions of Theorem~\ref{thm:array}, polynomial $B$, and uniformly in $0\le\nu\le1$, optimal one-round width satisfies
\begin{equation}\label{eq:lastcost}
 Q\asymp \left[BG_2+(1-\nu)^2\frac{B^2 G_2}{\nu+B\sqrt{G_2}}\right]^{-1}.
\end{equation}
In particular the independent and best joint panel costs are respectively $\Theta(1/(BG_2))$ and $\Theta(1/(B\sqrt{G_2}))$. Every predetermined proper subset of individual replies in every panel has exactly the independent law. The second service can be implemented by a single parity constraint on threshold halves.
\end{theorem}

\begin{proof}
\smallhead{Panels containing any visible input.}
At least one threshold goes unused. Thus these panels have independent law. The one-query bound remains $O(G_2)$ in expected squared Hellinger. Indeed for two values of $\sigma$ first change the interaction sign without the new term, as before. Then add the new term. At the $Y$ response this costs $O(\epsilon^2)=O(G_2)$. At any other response there is no change unless $Y$ is observed. When it is, the extra term is constant in $X$ and cancels in the conditional ratio if the interaction averages to zero both with and without the answer specified. Otherwise the change is bounded by a constant times the same $g(a)$ as before, by the positive lower bound on denominators. The missing-sign argument and geometric sum still apply. Hence the panel costs $O(BG_2)$.

\smallhead{Entirely blank panels.}
Let $P_0,P_1$ be their two laws. Under the independent component their density relative to uniform signs is respectively $1$ and
$A(y)=\prod_{j=1}^B(1+\epsilon y_{Y,j})$.
Since every proper marginal agrees with the product law, cancellation along each coordinate forces the two full densities to be
\[
       1+\kappa_0\chi(y),\qquad A(y)+\kappa_1\chi(y),
               \qquad\chi(y)=\prod_{i,j}y_{i,j}.
\]
The two coefficients equal the expectations of $\chi$ since at least one site is fair in both experiments. In the independent component both expectations vanish. In the remaining component, coupling by identical thresholds changes any reply with probability at most $B\epsilon/2$ in total. Hence
\[
       |\kappa_0|\le1-\nu,\qquad
       |\kappa_1-\kappa_0|\le (1-\nu) B\epsilon .
\]
For $\nu=1$ these bounds are immediate. For $\nu<1$ the residual threshold law retains all proper uniform marginals by subtraction.

Since $B\epsilon=o(1)$, the uniform average of $(A-1)^2$ is $(1+\epsilon^2)^B-1=O(B\epsilon^2)$. If $\nu\ge B\epsilon$, use the chi-squared bound with denominator at least $\nu$ to obtain
\[
 H^2(P_1,P_0)\le C \frac{B\epsilon^2+(1-\nu)^2 B^2\epsilon^2}{\nu}.
\]
For $\nu\ge1/2$ this is bounded by a constant times the bracket in \eqref{eq:lastcost}. For $\nu<1/2$ its second numerator term absorbs the first up to constants, giving the same conclusion. If $\nu<B\epsilon$, use $H^2\le2\TV\le B\epsilon$ by the common-threshold coupling. This too is at most a constant times that bracket. Summing over panels and using the target TV gap proves the lower bound.

\smallhead{Achievability.}
Use all $N$ threshold half-signs conditioned on their product being positive, with independent jitter and refresh to independent thresholds with probability $\nu$. Any proper subset has independent law. The $B$ replies for $Y$ on blank calls form a proper subset of all entries. These replies are therefore independent. Testing their mean against $\epsilon/2$ costs $O(1/(B\epsilon^2))$ panels.

Alternatively, read just the product of all replies in a blank panel. Its probability of being negative is
\[
                  p_0=\nu/2,\qquad
                  p_1=\frac{1-(1-\nu)(1-\epsilon)^B}{2}
\]
in the two cases. This follows by integrating the product of conditional means over the two halves at each entry as in Lemma~\ref{lem:panel}. The difference is at least $(1-\nu)B\epsilon/4$ for sufficiently large $r$. Both variances are bounded by $\nu+B\epsilon$. Comparing the empirical fraction to the midpoint by Chebyshev's inequality therefore costs at most a constant times the reciprocal of the second term in \eqref{eq:lastcost}, whenever that term is positive. Choose the cheaper route and concurrently identify orientations and preferred signs with $O(\log r)$ panels as before. The latter cost is negligible. Resample privately after recovery.
\end{proof}

The matching calibration $\epsilon=\sqrt{G_2}$ places the marginal signal at the scale of the root mean square interaction under uniform guesses. The independent and joint call counts scale as $\epsilon^{-2}$ and $\epsilon^{-1}$. This quadratic gain is exponential in word length. Even an adaptive reader of at most $N-1$ replies per panel cannot observe the extra information. For fixed query lists and reader coins, each decision-tree leaf specifies signs on a proper subset of entries in every panel. Its probability is therefore identical under both services. Exact probabilities, if given to the caller, expose the small signal directly.

\smallhead{Learning the exact family.}
None of the hidden parameters requires a large training sample. In the triple model, estimate each of the three within-triple product means from complete words. One has magnitude $1-2\eta$ and its sign gives $\theta_i$. The other two vanish. The largest empirical magnitude locates the correlated pair. Use a fresh split to estimate $\sigma$ by the sign of the average of $Y\prod_i C_i$. With correct structure the expectation is $\sigma\lambda\E g(A)$ in \eqref{eq:gate}, with an additive shift at most $\epsilon$ in \eqref{eq:last} (in fact the shift averages to zero). Its magnitude stays bounded away from zero. Hoeffding's inequality and a union bound give exact parameter recovery with probability $1-\zeta$ from $O(\log(r/\zeta))$ independent words. The pair version uses single-position means in the first step. The conditional tables need not be stored. For any query, under the product reference, compute the conditional distribution of the number of mismatches and the signed product by a recurrence over independent blocks, tracking the count and the parity. Weight the final states by \eqref{eq:gate} or \eqref{eq:last}, also averaging over $Y$ when hidden. Repeating the calculation with an answer fixed gives its conditional probability by a ratio. Each block has at most eight assignments, so this computation is polynomial in arithmetic operations.

On correct recovery the learned interface is exactly the one analyzed above. An error probability $\zeta$ changes the output law of any decoder by at most $\zeta$ by coupling, so the separations persist at sufficiently small fixed $\zeta$. A learner keeping the parameters can sample directly. The costly problem arises when a different algorithm receives only sampled conditional replies.

\subsection{What a distributed sampler must share}\label{sec:latent}

A term of real tensor rank one produced the entire difference in the preceding examples. Does this imply low cost for implementing the sampler? Consider a concrete restriction. Partition the $N=nB$ threshold entries into $K$ nonempty groups, $n\le K\le N$. For example, there may be one processor per site, or one per threshold. Fix the partition before drawing any randomness. A hidden discrete variable $Z$ is sampled once per panel and is available to all processors. Charge all common randomness to $Z$. Conditional on $Z$, processors use independent private randomness, with arbitrary dependence within each processor. The threshold law must still have independent uniforms on every proper subset. The decoder sees only the replies. This is a common-randomness model for distributed simulation \cite{common,distributed}. The bounds below concern the entropy or support of $Z$ \emph{per panel}, not the running time of a centralized random number generator.

\begin{theorem}[Cost of a shared latent variable]\label{thm:latent}
Use the triple target \eqref{eq:last}, with the assumptions of Theorem~\ref{thm:last} and no required refresh floor. Put $\gamma=B\epsilon$. For $0\le D\le1/4$ impose $H(Z)\le K-1-KD$ bits for each query list. The optimal one-round panel count satisfies
\begin{equation}\label{eq:latent}
                       Q\asymp\frac{D+\gamma}{\gamma^2}.
\end{equation}
Alternatively, under only a support-size bound, $2^{K-1}$ states suffice to attain $\Theta(1/\gamma)$ panels. If even one state is removed from that allowance, the leading exponential rate returns to that of independent sampling, namely $\log Q=-2\log\epsilon+O(\log n)$.
\end{theorem}

\begin{proof}
Consider a blank panel at zero marginal signal. For each processor take the product of all its replies, giving a vector $W$ of $K$ signs. The vector has independent fair signs on every proper subset. Its law is
\[
            \Pr(W=w)=2^{-K}\left(1+\kappa\prod_i w_i\right),
              \qquad \kappa=\kappa_0,\quad v=1-|\kappa|.
\]
The factorization conditional on $Z$ expresses this table as a nonnegative mixture of products. For a given mechanism the proof of Theorem~\ref{thm:last} already bounds the squared Hellinger distance on a blank panel by
\[
                 C\min\{\gamma,\gamma^2/v\}
                     \le 2C\gamma^2/(v+\gamma).
\]
Indeed the null density is bounded below by $v$, and the change in parity coefficient is at most $\gamma$ by identical thresholds. At $v=0$ use only the linear bound. Nonblank panels have expected squared distance $O(BG_2)=O(\gamma^2/B)$.

\smallhead{Entropy converse.}
Given $Z$, let $m_i$ be the conditional means of $W_i$. Guess their individual most probable signs. The conditional probability of getting the entire vector right is $\prod_i[(1+|m_i|)/2]$. This is at least $\prod_i|m_i|$. Averaging gives success probability at least $|\E\prod_i m_i|=|\kappa|$ by conditional independence. If $v\le1/2$, encoding whether the guess failed and then the vector on failure gives $H(W\mid Z)\le h_2(v)+Kv$, with $h_2$ binary entropy in bits. Since $K-1$ signs of $W$ are independent,
\[
             KD\le H(W)-H(Z)\le H(W\mid Z)\le h_2(v)+Kv .
\]
Now $\epsilon\ge2^{-r/2}$ from the zero-mismatch term of $G_2$. For $x\ge\gamma$ we have $h_2(x)\le x\log_2(e/x)\le Kx/3$ for all sufficiently large $r$. Apply this to $x=\max(v,\gamma)$ when $v\le1/2$. Hence $v+\gamma\ge c(D+\gamma)$, which also holds for larger $v$. The panel bounds and target separation give the lower bound of \eqref{eq:latent}.

\smallhead{Attainment.}
With probability $\nu=2(D+\gamma)$ send a distinguished refresh label. Processors then use independent uniforms. Otherwise send a uniform vector of $K$ signs of positive product. Each processor independently draws fair threshold halves conditional on its assigned product, and uses independent jitter. This implements precisely the full parity law with refresh $\nu$. For large $r$,
\[
             H(Z)=h_2(\nu)+(1-\nu)(K-1)
                    \le K-1-KD
\]
by the entropy estimate just used. Since $1-\nu$ stays bounded below, Theorem~\ref{thm:last}'s product test gives the upper bound. The entropy construction uses $2^{K-1}+1$ states, including the refresh label. With a support budget of $2^{K-1}$ alone, omit refresh.

\smallhead{Removing one state.}
By the strong-mode bound of Mont\'ufar and Morton \cite[Theorem 3.7]{mode}, a mixture of $L$ products on the binary cube has at most $L$ points whose mass exceeds the sum over their Hamming neighbors. Indeed each such point must satisfy the strict inequality for some mixture component, and a product law can have at most one such point, its unique coordinatewise mode. When $2-v>Kv$ every favored parity pattern in the displayed law of $W$ has this property. There are $2^{K-1}$ such patterns. Thus any smaller support forces $v\ge2/(K+1)$. The panel bounds give $Q\ge c/(K\gamma^2)$, while independent draws use a constant $Z$ and $O(1/(B\epsilon^2))$ panels. Polynomial $K,B$ give the claimed exponent.
\end{proof}

In particular an entropy deficit of one bit and a support deficit of one state each destroy the improved exponent in this model. The product tensor perturbation is inexpensive with signed coefficients. A nonnegative factorization across the processors has a different cost. The strong-mode bound and common-entropy formulation are prior results. Their role here is to translate a restriction on the randomization into a lower bound on the number of model calls.

\smallhead{A binary consequence independent of the triple target.}
For any $K\ge2$, let one sign per processor be uniform product on
every proper subset, with conditional independence given $Z$. The
only possible nonconstant Fourier coefficient is the parity
coefficient $\kappa$. The perturbation of the uniform table is
one signed product when $\kappa\ne0$. The full table has real rank
at most two. At $|\kappa|=1$ its nonnegative tensor rank is exactly
$2^{K-1}$, by the strong-mode argument and the singleton decomposition.

More generally edit only the last sign, changing $+1$ to $-1$ with
private probability $2\delta$. Write $P$ and $R$ for the original
and edited tables and $v=1-|\kappa|$. Since every cell of $P$ has
mass at least $2^{-K}v$ and every change has magnitude at most
$4\delta\,2^{-K}$, for $v>0$
\[
          H^2(P,R)\le\sum_w (P(w)-R(w))^2/P(w)
                     \le16\delta^2/v .
\]
Thus $H^2(P,R)\ge c\delta$ forces $v\le16\delta/c$, also true at
$v=0$. If $K\delta\to0$ with $c>0$ fixed, eventually
$v<2/(K+1)$. In that regime every such realization requires
$|\operatorname{supp} Z|\ge2^{K-1}$ and
$H(Z)\ge K-1-h_2(v)-Kv=K-1-o(1)$ by the preceding proofs.
The edit and the scaling matter. This is a local statement about a
specified observation channel. The generation conclusion of
Theorem~\ref{thm:latent} also uses its nonblank-panel converse.

\subsection{Finite checks on exact targets}

With $\rho=.5,\eta=.02,\tau=.1,\lambda=.9$ in the pair model, we enumerated every context, parameter and hidden response for $r=1,\ldots,4$. At $r=4$ there were 30,233,088 conditional means. The largest discrepancy between direct joint marginalization and the analytical calculation was below $7\cdot10^{-16}$. At equal call counts the independent decoder used the budget left after structure estimation for fresh uniform assignments. For $r=12$ at 256 calls its parameter error was $.0562$ versus $.0791$ for parity panels of four. At $r=32$ at 19,916 calls the errors were $.2966$ versus $.0826$. The larger trials use multinomial histograms of the assignments and answers. Nine small runs also simulate the individual thresholds. The supplement contains the code and separate results for the triple model.

\begin{table}[ht]
\centering\small
\caption{Testing the weak marginal in \eqref{eq:last} with $B=n=3r+1$, $\rho=.65$, $\eta=.02$, $\tau=.1$ and $\lambda=.9$. Every proper subset of the panel is independent. The two errors concern the sign test on blank inputs alone, at equal prior probabilities.}
\label{tab:last}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$r$ & Entries per panel &$\epsilon$ & Calls &Independent& Joint\\
\midrule
32 &9,409&.01561&679&.41941&.01548\\
48 &21,025&.001574&4,060&.48001&.02453\\
64 &37,249&.0002439&24,897&.49232&.02487\\
96 &83,521&$3.81\cdot10^{-6}$&1,573,316&.49905&.02500\\
\bottomrule
\end{tabular}
\end{table}

We also fitted the triple model of \eqref{eq:last} from complete words, using half of each training set for structure and half for the interaction. With $r=256$ we recovered every parameter on 9, 930 and 1,024 of 1,024 independent fits at 16, 32 and 64 words respectively. At 64 words all 1,024 fits likewise succeeded for each of $r=32,64,128$. These are model-specific estimators given the triple partition. Observing no failures does not certify zero risk.

In Table~\ref{tab:last}, reject zero bias upon seeing one negative product in any panel, with no refresh. Use the smallest panel count giving miss probability at most $.05$. The independent test uses the likelihood ratio for the binomial count. These are finite probability calculations, not observations of actual service traffic. They exclude the identical extra cost of structure estimation and do not optimize over alternative nonblank inputs. For instance, at $r=64$ a reader can inspect 37,248 of the 37,249 responses in each panel and still see exactly the independent law. Reading the final response allows the product test. Integer enumeration on smaller arrays confirmed 701,440 marginal atom identities after deleting a single entry. We also checked the Hellinger calculation by summation over counts and parity in 168 settings. A separate calculation checked 180 entropy budgets and 56 strong-mode counts, including equality at the mode threshold.

\section{A fitted predictor with several contexts per head}\label{sec:model}

\subsection{The source and its training masks}
Let $d\ge2$ vertices carry $r$ signs each. Write $M=dr$ and $i=(v,j)$ for a sign coordinate. The unknown $\theta_i\in\{-1,1\}$ indexes a law $P_\theta$. Its word consists of $h$ independent copies per coordinate of the pair
\[
                      (U,\; U\theta_i E).
\]
Here $U$ is a fair sign, $\Pr(E=-1)=q\in(0,1/2)$ is fixed, and all $U,E$ are mutually independent. Write $\mu=1-2q$, take $h$ odd, and put $n=2Mh$. Every word has positive probability. The source has no dependence between vertices. The pair locations, $q$ and design are public.

For each vertex $v$ choose a nonempty family $\cP_v$ of distinct subsets of $[d]\setminus\{v\}$. A training mask $(v,P)$ presents every pair at $v$ as a singleton, with a fair choice of visible side. It exposes both members of every pair at vertices in $P$ and hides both everywhere else. Use all these masks on the same training word. One may include several alternative contexts for the same target and include nested or cyclic requirements. Let $L=\max_v|\cP_v|$.

Encode a partial word $z$ by one category per sign coordinate. If all its replicas are empty use $\emp$. If all are singletons use $\st$. If all are full use $\ff_+$ or $\ff_-$ according to the majority of their observed products. Use one extra category for the remaining cases. Write $s(z)$ for the resulting vector. Let $s_{vP}(\theta)$ be the vector with $\st$ at $v$, $\ff_{\theta_i}$ at every coordinate in $P$, and $\emp$ elsewhere.

\subsection{The empirical rule}
Take the majority $\hs_i$ of the $h$ products of target and visible partner at coordinate $i$ in its training masks. The copies of the word across masks give no extra independent information. Majority is the maximum likelihood sign in the specified two-candidate model. The calibrated training target is $\mu\hs_i$. The input keys are the actual training vectors $s_{vP}(\hs)$, obtained from visible values. No unknown sign outside the training word is used.

Choose $0<\rho<1$ and use the product kernel
$K(s,s')=\rho^{\Ham(s,s')}$. Each categorical factor is the sum of a constant kernel of weight $\rho$ and an equality kernel of weight $1-\rho$. Regress the calibrated targets on the keys for the head in question by minimum-norm interpolation. The same function is used across both sides and all replicas of the pair. The Gram matrix and coefficients for vertex $v$ are
\begin{equation}\label{eq:gram}
      G_{P,P'}=\rho^{r|P\triangle P'|},\qquad
      w=G^{-1}\mathbf1.
\end{equation}
They are public and independent of $\theta$. When the partner $x$ of a hidden member at $i=(v,j)$ is visible, the fitted signed mean is
\begin{equation}\label{eq:fitted}
   m_i(z)=\mu x\hs_i S_v(z),\qquad
   S_v(z)=\sum_{P\in\cP_v} w_P
              \rho^{\Ham(s(z),s_{vP}(\hs))}.
\end{equation}
The index on $m_i$ suppresses the replica and side. With no partner visible the mean is zero. In particular the all-hidden word supplies simultaneous fair controls for every site. The model reports conditionals separately and need not be a coherent joint law.

Formula \eqref{eq:fitted} follows by projecting an interpolant onto the span of its kernel sections, then solving the interpolation equations. The head has several distinct keys when $|\cP_v|>1$. The features and the calibration are supplied inductive assumptions. This is a specific trained kernel model, not a claim of feature discovery by gradient descent.

\begin{lemma}[Positive interpolation]\label{lem:gram}
Assume throughout that
\begin{equation}\label{eq:separate}
                        L\rho^{r/2}\le1/4 .
\end{equation}
The coefficients in \eqref{eq:gram} satisfy $1-(L-1)\rho^r\le w_P\le1$. For every partial word, $0<S_v(z)\le1$. At any training key of $v$, $S_v=1$.
\end{lemma}
\begin{proof}
The maximum absolute row sum of $G-I$ is at most $\eta=(L-1)\rho^r$. The inverse series gives $\|w-\mathbf1\|_\infty\le\eta/(1-\eta)<1$, hence positivity. Each interpolation equation gives the claimed upper and then lower bounds. If the distance $a$ to the nearest key exceeds $r/2$, sum the $L$ terms directly. Otherwise let $w_0$ denote the nearest coefficient. By the triangle inequality and its interpolation equation,
\[
 S_v(z)\le w_0\rho^a+(1-w_0)\rho^{-a}\le1 .
\]
For the last inequality put $u=\rho^a\le1$ and use $(1-w_0)/w_0\le\eta/(1-\eta)\le\rho^{r/2}\le u$.
\end{proof}

\smallhead{Statistical error is small.}
Let $p_h=\Pr\{\Bin(h,q)>h/2\}$ and $\beta=1-(1-p_h)^M\le Mp_h$. The event $\hs=\theta$ has probability $1-\beta$ for every parameter. Conditional on it, consider a fresh test word with any prescribed training mask $(v,P)$. A nonempty parent group gives exactly its correct key unless at least one required majority is wrong, with failure probability at most $Mp_h$. At the correct key the prediction equals the true single-site conditional. On an incorrect key it lies between the true answer and fair, by Lemma~\ref{lem:gram}. Positions with both members hidden are always correct marginally. Thus the expected summed excess log loss per word on any such mask is at most $n Mp_h\log 2$. Even the error on the bad training event is bounded by a constant per symbol since $q>0$. As $p_h\le e^{-2h(1/2-q)^2}$, a sufficiently large odd $h$ of order $\log M$ makes the failure probability and total excess smaller than any specified inverse power of $M$. We impose no such guarantee on other masks.

If exact probabilities were public, an all-singleton probe with visible signs $+1$ would reveal every fitted sign immediately by positivity. The effect studied here comes entirely from the stochastic observations of the same fitted function.

\section{Width at fixed depth}\label{sec:main}
The sampler knows the design, although neither training examples nor parameters are visible. Within a round it can specify arbitrary partial words in up to $Q$ independent panels, each of size $B$. No input in that round can depend on its responses. Between rounds it can use the entire history, unlimited computation and private randomness. A call returns one sign at every hidden position, with different positions independent in a call. This is a collection of draws from single-site marginals. An exact joint conditional completion of the empty mask would solve a different problem immediately.

Write $Q_t(\nu)$ for the least width in \emph{panels} to generate a word within TV distance $1/4$ of $P_\theta$ for every $\theta$ in at most $t$ rounds. The law averages over training and sampling. The total number of calls is at most $tBQ_t$. For a different fixed tolerance $0<\epsilon<1/2$, one may take $\beta\le\min\{\epsilon/2,(1/2-\epsilon)/4\}$ and set the decoder failure budget to $\epsilon/2$. Constants may then depend on $\epsilon$. We assume $\beta\le1/32$ and $1\le t\le d$.

\smallhead{What one batch can resolve.}
For $k\ge0$ start with $S_0(k)=\varnothing$ and compute
\begin{equation}\label{eq:closureS}
 S_{\ell+1}(k)=S_\ell(k)\cup
    \bigcup_{(v,P):\,P\in\cP_v,\ |P\setminus S_\ell(k)|\le k}
                             (\{v\}\cup P).
\end{equation}
All qualifying contexts count, including those of already known vertices. Define
\[
 k_t=\min\{k:S_t(k)=[d]\},\qquad b=r k_t,\qquad
 \cost_\nu(b)=\E_{A\sim\Bin(b,1/2)}J_\nu(\rho^A).
\]
The sets are monotone in $k$ and $k_t\le d-1$. In a single round the algorithm can try guesses for a context. Changing one guessed parent sign changes the magnitude at the target, even if its own sign was already known. This accounts for including the parents in \eqref{eq:closureS}. The closure for one context per target under exact compactly supported predictions appeared in the companion manuscript \cite{companion}.

\begin{theorem}[Cost of stochastic access]\label{thm:widthS}
Under \eqref{eq:separate}, for fixed $q,\rho$ and every $0\le\nu\le1$, there are constants $c,C>0$ depending only on $q,\rho$ such that
\begin{equation}\label{eq:widthS}
 \frac{c}{t^2 B^2 n d^4\,\cost_\nu(b)}
          \le Q_t(\nu)
          \le \frac{C n^{C}}{\cost_\nu(b)} .
\end{equation}
In particular if $B$ is polynomial in $n$ then
$\log Q_t(\nu)=-\log\cost_\nu(b)+O(\log n)$.
The upper bound counts only panels. It does not charge for reading an arbitrarily large public list of contexts.
\end{theorem}

\begin{corollary}[An exponential difference]\label{cor:rates}
Set $a_j=(1+\rho^j)/2$. For polynomial $B$,
\[
  \log Q_t(0)= b\log(1/a_1)+O(\log n),\qquad
  \log Q_t(\nu)= b\log(1/a_2)+O(\log n)
       \quad(\nu>0\text{ fixed}) .
\]
\end{corollary}
\begin{proof}
We have $\cost_0(b)=a_1^b$ and $a_2^b/(1+\nu)\le\cost_\nu(b)\le a_2^b/\nu$ when $\nu>0$.
\end{proof}

The distinction is exponential in $b$ when $b\gg\log n$. If each vertex has two singleton parent sets, one for each neighbor on a cycle of length at least three, no vertex is eligible at $k=0$ and all are eligible at $k=1$. Thus $b=r$ for any $t$. For a different example take $\cP_v=\{\{1,\ldots,v-1\}\}$. Each round gains $k+1$ vertices until completion, so $b=r(\lceil d/t\rceil-1)$. The theorem covers both cycles that resist additional rounds and chains that benefit from them.

\section{Why arbitrary probes cannot do better}\label{sec:lower}

Use a uniform prior on $\theta$ for the lower bound. Condition first on correct training majorities, so that $\hs=\theta$. This leaves the prior uniform. To compare actual and simulated executions we drop terms of \eqref{eq:fitted} from the mean before randomizing. Conditioning on earlier successful guesses instead would make the remaining parameters hard to control.

\begin{lemma}[Omitted terms]\label{lem:omit}
Suppose a set $S$ of vertices has been revealed and its complement consists of independent fair signs. Fix a query independently of those remaining signs. In one head, omit all contexts with at least $k_t$ parents outside $S$. For the resulting difference $\Delta$ of signed means,
\[
                         \E J_\nu(|\Delta|)\le C d^4\cost_\nu(b).
\]
\end{lemma}
\begin{proof}
Write $D_P$ for the distance to a key. Each omitted key has at least $b$ unknown full products. For a full query feature, the proposed majority product is a fixed guess, with a fair chance of mismatch. A nonfull feature costs one mismatch for sure. Ignoring other disagreements gives $\E J_\nu(\rho^{D_P})\le\cost_\nu(b)$. If $L$ is polynomial in $n$, summing with a factor $L^2$ already suffices for the logarithmic statement. We give a uniform argument for longer lists.

For each external vertex $u\ne v$ let $e_u$ count features unequal to $\emp$ and $f_u$ count features not of full type. A mixed feature counts in both. Write
\[
     c_P=\sum_{u\notin P,\,u\ne v}e_u+\sum_{u\in P} f_u .
\]
We claim $\E J_\nu(\rho^{D_P})\le \rho^{c_P/2}\cost_\nu(b)$. To see this start with $b$ independent fair mismatches, one for each selected unknown parent bit. Holding other errors fixed, replace a fair mismatch by a certain mismatch wherever required. The ratio of the resulting contribution to the previous one is at most
\[
     \frac{2J_\nu(\rho x)}{J_\nu(x)+J_\nu(\rho x)}
                  \le\frac{2\rho}{1+\rho}\le\sqrt{\rho},
\]
since $J_\nu(\rho x)\le\rho J_\nu(x)$. Each additional certain mismatch also costs a factor at most $\rho$. This proves the claim.

The function $\sqrt{J_\nu(x)}$ is increasing and subadditive, since its ratio to $x$ decreases. The absolute values of the coefficients multiplying each kernel are at most one. The triangle inequality in $L^2$ therefore gives
\[
 (\E J_\nu(|\Delta|))^{1/2}
     \le\sqrt{\cost_\nu(b)}\sum_{P\in\cP_v}\rho^{c_P/4}.
\]
The sum is at most $L$, and also at most
$\prod_{u\ne v}(\rho^{e_u/4}+\rho^{f_u/4})\le(1+\rho^{r/4})^{d-1}$,
by $e_u+f_u\ge r$ and convexity. If $d\rho^{r/4}\le1$ the latter is at most $e$. Otherwise \eqref{eq:separate} gives $L\le d^2/4$. Squaring finishes the proof.
\end{proof}

\begin{proof}[Lower bound of Theorem~\ref{thm:widthS}]
If $k_t=0$ the claim follows from $Q_t\ge1$ after decreasing $c$. Indeed an output independent of $\theta$ guesses all majorities correctly with prior probability at most $2^{-M}$, whereas the true law does so with probability $1-\beta$.

Otherwise run the closure at $k=k_t-1$. In round $\ell$ the simulator keeps only terms with $|P\setminus S_{\ell-1}(k)|\le k$ and uses the actual panel mechanism on the resulting means. All retained coefficients from $G^{-1}\mathbf1$ are public. The signs required for both the key and the response now belong to $S_\ell(k)$. Positivity and Lemma~\ref{lem:gram} ensure valid means after deletion. By induction the simulated history up to round $\ell-1$ and the next query list are functions only of the signs in $S_{\ell-1}(k)$ and independent randomness.

For a simulated history, compare the true and simulated next-round distributions at the same $\theta$. Squared Hellinger is subadditive for product laws, by multiplication of affinities. Combining Lemmas~\ref{lem:hell} and~\ref{lem:omit} across at most $Q$ panels and $n$ sites gives an expected squared Hellinger distance at most $C_\mu Qn B^2 d^4\cost_\nu(b)$. The expectation includes $\theta$ under the simulated history. Consequently the expected TV distance is at most the square root of this bound.

Telescope the transcript laws using executions with the first $\ell$ rounds simulated and the remaining rounds real, including $\theta$ in the comparison. Consecutive executions share the simulated prefix, differ in a single transition and use the same continuation. By contraction their TV distance is bounded by the expected transition TV. Thus total TV is at most
\[
                    C_\mu t\sqrt{Qn B^2 d^4\cost_\nu(b)} .
\]
This is a stochastic form of progressive exposure \cite{kou}, with a deliberately loose polynomial factor in $t$.

Since at least one vertex remains outside $S_t(k)$, the simulated output gets all majorities right with probability at most $2^{-r}$. Even allowing arbitrary success on failed training, the real success probability is at most $\beta+2^{-r}$ plus the preceding TV bound. The accuracy requirement forces it to be at least $1-\beta-1/4$. The gap is at least $3/16$. Rearranging proves the lower bound.
\end{proof}

\section{An algorithm that attains the rate}\label{sec:upper}

A potential problem with several keys is that a second key may give a large response at a nearly correct guess for the first. The following argument controls this effect under a distribution that gives more weight to informative guesses.

\begin{lemma}[Finding a usable center]\label{lem:shell}
Fix a context $(v,P)$ whose known parents are set correctly, and suppose $\ell$ individual signs in its remaining parents must be guessed. Set every pair in those parents to full with its guessed product in all replicas. Use singleton pairs with visible values $+1$ at $v$, and leave everything else empty. Write $a$ for the number of wrong guesses and $R=S_v/\rho^a$. Put $p_j=2^{-\ell}\binom{\ell}{j}$ and choose
\[
                 j\in\arg\max_{0\le u\le\ell}p_u J_\nu(\rho^u).
\]
Under uniform guessing, with probability at least $p_j/2$ we have both $a=j$ and $R\le4(\ell+1)$. At any guess, flipping one guessed sign increases $S_v$ if that guess was wrong and decreases it if it was correct. The absolute change is at least $\frac34(1-\rho)\rho^a$.
\end{lemma}
\begin{proof}
The chosen key contributes $w_P\rho^a$. Every other term involving a flipped parent changes in the same direction, while terms omitting that parent are unchanged. This proves the last assertions. A different key $P'$ adding a parent outside $P$ or dropping a known parent incurs extra distance at least $r$. If it drops only guessed parents, each dropped vertex $u$ incurs extra distance $r-a_u$, where $a_u$ is its number of errors. All these increments are nonnegative.

Tilt the uniform guessing law by the factor $J_\nu(\rho^a)/\cost_\nu(\ell)$. Given all other guesses, any one error has conditional probability at most $\rho/(1+\rho)$ by the ratio bound in Lemma~\ref{lem:omit}. The same holds given a subset of the other guesses by averaging. Hence, by successive conditioning,
\[
 \E_{\rm tilt}\rho^{r-a_u}\le
    \big(\rho+(1-\rho)\rho/(1+\rho)\big)^r
       \le \rho^{r/2}.
\]
It follows that $\E_{\rm tilt} R\le1+L\rho^{r/2}\le5/4$. The maximizing shell has tilted mass at least $1/(\ell+1)$. Markov's inequality shows at least half this shell satisfies the required bound, and tilting preserves the uniform conditional law within a shell.
\end{proof}

\begin{proof}[Upper bound of Theorem~\ref{thm:widthS}]
Condition on correct training. Follow \eqref{eq:closureS} with $k=k_t$. At the start of each round assume that the signs of the current set are known. Select at most $d$ eligible contexts, one witness for each newly added vertex. We show how to recover each selected target and its parents simultaneously. In Lemma~\ref{lem:shell}, $\ell\le b$.

\smallhead{Queries.}
Generate $N=\lceil2\log(64td)/p_j\rceil$ uniform centers independently. At each center and at all of its $\ell$ one-sign neighbors, request $T$ fresh panels, each with $B-1$ all-hidden controls followed by that probe. For each of the $r$ heads read the hidden partner of its first replica and compute the average of $2D$. This entire list is fixed before observing any answers. With probability at least $1-1/(64td)$ at least one center meets both conditions of Lemma~\ref{lem:shell}.

\smallhead{A verifiable decoding test.}
Set $z=\log(128td\,rN(\ell+1))$. For an average $\bar X$ use the set of candidate means
\[
 \rad(\bar X)=
 \left\{u\in[-\mu,\mu]: |\bar X-u|
        \le C_0\left(\sqrt{(\nu+|u|)z/T}+z/T\right)\right\}.
\]
One can take the interval hull. Lemma~\ref{lem:panel} gives $\Var(2D)\le2(\nu+|m|)$ and $|2D|\le2$. Bernstein's inequality and a union bound, with $C_0$ a sufficiently large absolute constant, give simultaneous coverage except with probability $1/(64td)$. On coverage, every point of the hull is within
\[
 C_1\left(\sqrt{(\nu+|m|)z/T}+z/T\right)
\]
of the true mean $m$. Indeed the two defining inequalities bound $|u-m|$ by twice the radius at $m$ plus $C_0\sqrt{|u-m|z/T}$. Absorb half the left side using the arithmetic--geometric mean inequality.

Accept a center if every target interval excludes zero and, at the first head, the absolute-value interval at the center is disjoint from that at each neighbor. Discard empty intervals. The sign of each center mean gives the corresponding target sign. An increase of magnitude at a neighbor means the flipped guess was wrong. On simultaneous coverage any accepted center therefore recovers all required signs. If no center passes, declare failure.

\smallhead{Cost.}
At a usable center all magnitudes are at least $3\mu\rho^j/4$ and at most $4\mu(\ell+1)\rho^j$. A neighbor increases a kernel term by at most a factor $1/\rho$. The magnitude gap is at least $\gamma\rho^j$, where $\gamma=3\mu(1-\rho)/4$. Thus
\[
             T=\left\lceil C_2(\ell+1)z/J_\nu(\rho^j)\right\rceil
\]
with $C_2$ depending only on $\mu,\rho$ makes the hull errors at these points smaller than $\gamma\rho^j/4$. That center passes, including when $\ell=0$ and there are no neighbors. Since $p_j\ge2^{-\ell}$, $z=O(\ell+\log n)$. The panel count per context is bounded by
\[
 N(\ell+1)T\le
   \frac{\Pol(n)}{p_j J_\nu(\rho^j)}
 \le\frac{\Pol(n)}{\cost_\nu(\ell)}
 \le\frac{\Pol(n)}{\cost_\nu(b)},
\]
where the middle polynomial absorbs $\ell+1$. The last step follows by adding independent mismatches. The probability of any error, by a union bound up to the first failed round and including training, is at most $\beta+1/32$. Resampling the word from the recovered signs with fresh private randomness gives at most this TV error by coupling. This proves \eqref{eq:widthS}.
\end{proof}

\section{How fast must refresh disappear?}

Write $s=\log(1/\rho)$, $x_j=\rho^j/(1+\rho^j)$ and $c_j=-\log a_j$. For $b\ge1$, parameterize the refresh probability by $\nu=e^{-\alpha b}$ with $\alpha\ge0$, including $\alpha=\infty$.

\begin{corollary}[Three regimes]\label{cor:three}
Uniformly in $\alpha$, for polynomial panel sizes,
\[
 \log Q_t(\nu)=b\price(\alpha)+O(\log n),\qquad
 \price(\alpha)=\begin{cases}
      c_2-\alpha,&0\le\alpha\le s x_2,\\
      \kl(\alpha/s\,\|\,1/2)+\alpha,&s x_2\le\alpha\le s x_1,\\
      c_1,&s x_1\le\alpha .
 \end{cases}
\]
Here $\kl(x\|1/2)=\log 2+x\log x+(1-x)\log(1-x)$ with the usual continuous extension.
\end{corollary}
\begin{proof}
For $x=j/b$, evaluate the binomial law with parameter $x$ at its mode $j$. This gives
\[
   (b+1)^{-1}\le 2^{-b}\binom bj\,e^{b\kl(x\|1/2)}\le 1.
\] Also $J_\nu(e^{-bsx})$ is within a factor two of $\exp(-b[sx+(sx-\alpha)_+])$. Summing over $b+1$ shells changes the negative logarithm of the largest term by at most $\log(b+1)$. Thus minimize
\[
           \kl(x\|1/2)+sx+(sx-\alpha)_+
\]
on $[0,1]$. Rounding a minimizer to the grid costs $O(\log(b+1)/b)$ by continuity of entropy at this scale. On the two smooth pieces the unconstrained optima are $x_1$ and $x_2$ respectively, with the kink as minimizer when it falls between them. Evaluation gives the stated rates.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=36cm,y=22cm,font=\small]
\fill[pine!7] (.138629,.265) rectangle (.231049,.49);
\foreach \y in {.3,.35,.4,.45}
  {\draw[black!13] (0,\y)--(.3,\y);\node[left] at (0,\y){\y};}
\foreach \x in {0,.05,.1,.15,.2,.25,.3}
  {\draw[graytext] (\x,.265)--(\x,.261);\node[below] at (\x,.261){\x};}
\draw[graytext] (0,.49)--(0,.265)--(.3,.265);
\draw[navy,thick,line join=round] plot coordinates {(0.00000,0.470004) (0.00333,0.466670) (0.00667,0.463337) (0.01000,0.460004) (0.01333,0.456670) (0.01667,0.453337) (0.02000,0.450004) (0.02333,0.446670) (0.02667,0.443337) (0.03000,0.440004) (0.03333,0.436670) (0.03667,0.433337) (0.04000,0.430004) (0.04333,0.426670) (0.04667,0.423337) (0.05000,0.420004) (0.05333,0.416670) (0.05667,0.413337) (0.06000,0.410004) (0.06333,0.406670) (0.06667,0.403337) (0.07000,0.400004) (0.07333,0.396670) (0.07667,0.393337) (0.08000,0.390004) (0.08333,0.386670) (0.08667,0.383337) (0.09000,0.380004) (0.09333,0.376670) (0.09667,0.373337) (0.10000,0.370004) (0.10333,0.366670) (0.10667,0.363337) (0.11000,0.360004) (0.11333,0.356670) (0.11667,0.353337) (0.12000,0.350004) (0.12333,0.346670) (0.12667,0.343337) (0.13000,0.340004) (0.13333,0.336670) (0.13667,0.333337) (0.14000,0.330016) (0.14333,0.326813) (0.14667,0.323751) (0.15000,0.320828) (0.15333,0.318041) (0.15667,0.315389) (0.16000,0.312868) (0.16333,0.310478) (0.16667,0.308217) (0.17000,0.306082) (0.17333,0.304072) (0.17667,0.302185) (0.18000,0.300420) (0.18333,0.298775) (0.18667,0.297249) (0.19000,0.295841) (0.19333,0.294549) (0.19667,0.293372) (0.20000,0.292309) (0.20333,0.291358) (0.20667,0.290519) (0.21000,0.289791) (0.21333,0.289172) (0.21667,0.288661) (0.22000,0.288259) (0.22333,0.287962) (0.22667,0.287772) (0.23000,0.287687) (0.23333,0.287682) (0.23667,0.287682) (0.24000,0.287682) (0.24333,0.287682) (0.24667,0.287682) (0.25000,0.287682) (0.25333,0.287682) (0.25667,0.287682) (0.26000,0.287682) (0.26333,0.287682) (0.26667,0.287682) (0.27000,0.287682) (0.27333,0.287682) (0.27667,0.287682) (0.28000,0.287682) (0.28333,0.287682) (0.28667,0.287682) (0.29000,0.287682) (0.29333,0.287682) (0.29667,0.287682) (0.30000,0.287682)};
\foreach \x/\y in {0/.470004,.025/.445004,.05/.420004,.1/.370073,.125/.346049,.14/.332988,.15/.325135,.175/.308956,.2/.297831,.225/.291341,.25/.288504,.3/.287685}
 {\fill[clay] (\x,\y) circle[radius=1.65pt];}
\node[navy,anchor=west] at (.182,.462){\footnotesize Limiting exponent};
\draw[thick,navy] (.163,.462)--(.18,.462);
\node[clay,anchor=west] at (.182,.439){\footnotesize Finite sum, $b=256$};
\fill[clay] (.171,.439) circle[radius=1.65pt];
\node[rotate=90] at (-.034,.378){Cost per sign};
\node at (.15,.221){Refresh exponent $\alpha$};
\end{tikzpicture}
\caption{Natural-log cost per unresolved sign at $\rho=1/2$. Points show $-\log\cost_\nu(b)/b$, computed by summation. These are information rates, not measured optimal widths. Inside the shaded interval the dominant guess distance tracks the refresh level.}
\label{fig:curve}
\end{figure}

For example, at $\rho=1/2$ the two thresholds are approximately $0.13863$ and $0.23105$. A refresh probability tending to zero only as a power of $b$ leaves the leading coefficient at $0.47000$, whereas sufficiently rapid exponential decay reduces it to $0.28768$. In the intermediate region, the best shell lies strictly between the two endpoint optima.

\section{Two indistinguishable families of marginals}\label{sec:joint}

Suppose two services agree on the distribution of \emph{all} positions in any strict subpanel. Further suppose they agree on the distribution of \emph{all} calls at any one position. Even taken together these specifications need not fix the leading cost of generation.

Partition the output positions into groups of size at most $K$. Inside a panel, draw the refresh indicator once per group, independently between groups. Conditional on these indicators, use the same threshold construction as before, independently at each site. In particular, the parity bits themselves are never shared between sites. Every proper subpanel has a distribution independent of the indicators. Each complete single-site experiment still has precisely \eqref{eq:pmf}. These statements hold for any fixed inputs and fitted model.

\begin{theorem}[What shared randomness across sites can buy]\label{thm:group}
Fix $0<\nu<1$. Define
\[
             \eta_K=\frac{\nu}{\nu+(1-\nu)2^{K-1}} .
\]
For a polynomial number of sites and polynomial $B$, every such grouping has
$\log Q_t\ge-\log\cost_{\eta_K}(b)-O(\log n)$.
For each polynomial $K$ this is attained up to $O(\log n)$ on an augmented source with $K-1$ independent fair auxiliary symbols per original symbol. Group each original symbol with its own auxiliaries. On the \emph{same} augmented source using independent refresh at every position, the leading cost is instead $b c_2+O(\log n)$.
\end{theorem}
\begin{proof}
For the lower bound compare a true transition to its simulated version as in Section~\ref{sec:lower}. Inside one group change one site's vector of means at a time. Condition on all the other answers in this group. Their law is the same in the two adjacent experiments. At each other site the likelihood ratio of the parity branch to the independent branch is at most two, since the corresponding threshold density ratio is at most two and taking observations preserves this bound. Thus, given those answers, the chance of refresh is at least $\eta_K$. Conditional on them, the site being changed has exactly the local model with this posterior refresh probability. By Lemma~\ref{lem:hell} and monotonicity of $J$ in the refresh level, its squared distance is at most
\[
                  C_\mu B\sum_{i=1}^B J_{\eta_K}(|\Delta_i|).
\]
Integrate and use the triangle inequality for $H$ and Cauchy--Schwarz across sites inside each group. The loss is a factor at most $K$ in squared distance. Groups are independent. Lemma~\ref{lem:omit} and the transcript argument now give the lower bound, counting the augmented length when present.

For attainment, append the stated fair symbols to each word. Hide them in training, keep their fitted means zero, and let the other heads ignore them. At inference hide all auxiliaries. For each original position retain the response if, at every one of its $K-1$ auxiliaries, the product of the $B$ responses equals $+1$. Given parity this always happens, and given refresh it has probability $2^{-(K-1)}$. Thus acceptance has probability
\[
          a=1-\nu+\nu 2^{-(K-1)}
\]
and conditional on acceptance the original position has refresh probability exactly $\eta_K$. The auxiliary outputs are independent of the main responses given the branch. If $A$ denotes acceptance, use $2D\ind_A/a$ in place of $2D$. It is unbiased for $m$, bounded by $2/a$ in magnitude and has second moment at most $2(\eta_K+|m|)/a$. Repeat Section~\ref{sec:upper} with $\eta_K$ and changed constants, since $a\ge1-\nu$. Generate the extra symbols independently at the end.

For sitewise refresh, the same augmented instance is just the case of groups of size one in the converse. The sampler can ignore the auxiliary answers in the upper bound.
\end{proof}

With $K-1\ge b\log_2(1/\rho)$ we have $\eta_K=O_\nu(\rho^b)$, so $J_{\eta_K}(\rho^j)$ is comparable to $\rho^j$ for every $j\le b$. The leading cost is $bc_1$. More sharply, for $K-1=\lambda b+O(1)$, Corollary~\ref{cor:three} gives coefficient $\price(\lambda\log 2)$, since the refresh probability differs from $2^{-\lambda b}$ only by constant factors. At $\rho=1/2$ the limiting coefficient already reaches $c_1$ at $\lambda=1/3$.

\smallhead{No added symbols on a cycle.}
One switch for an entire panel also suffices when the ordinary probes leave enough sites empty. For the cycle in Section~\ref{sec:main}, each center and neighbor uses just the target and one parent. Every position in a third vertex is a simultaneous fair control. With $2rh\ge r\log_2(1/\rho)$ these sites give the same first-moment rate without adding a single symbol to the data. Filtering is now common to all target positions. Each head still has independent observations across panels, which is all the upper proof needs. In particular, for fixed $d\ge3$ and $h$ a sufficiently large odd multiple on the scale of $\log r$, the two services on this original family have exponentially different costs in $r$, even after matching both families of marginals.

\smallhead{An absolute limit.}
Consider any mechanism drawing a joint array of marginally uniform thresholds across sites and calls within each panel. The threshold law may use the query list and public past but cannot depend otherwise on hidden parameters, fitted means or training data. Use fresh randomness across panels. With both executions at the same history use identical thresholds. Their chance of differing in one reply is $|\Delta|/2$, regardless of other replies. The union bound and Lemma~\ref{lem:omit} at $\nu=0$ give transcript TV at most $C t Q n B d^4\cost_0(b)$ under the lower-bound prior and correct training. Thus the first-moment exponent is optimal even in this larger class. A law chosen using the unknown prediction could encode extra information in its dependence, outside this argument.

\smallhead{An optimality result with local refresh.}
Suppose instead that different sites are independent, each has independent uniform thresholds on every strict subset of its calls and its threshold law dominates $\nu$ times the independent law. No upper bound on a joint density is necessary. When changing one mean, condition on the other $B-1$ binary responses. Their unconditional law is the product law. To bound the probability that the remaining threshold falls in an interval of length $u$, drop one of the conditioning events in the numerator. The remaining $B-1$ threshold coordinates are independent. Dividing by the full conditioning probability gives an upper bound $u/q$, since the dropped sign had probability at least $q$. Each conditional outcome has probability at least $\nu q$ by domination. Thus Lemma~\ref{lem:hell}'s upper estimate still holds, with different constants. Unreported sites can first be completed with artificial zero means and then marginalized. Applying the same converse proves that the local parity mixture is optimal in exponent in this class.

\section{When a fair control is unavailable}\label{sec:bias}

A fair baseline is special. We next compute the penalty for a fixed bias in a related experiment. This variant keeps the fitted function and source but changes the output link. It isolates an obstacle for observation design. The training loss guarantee still concerns the underlying predictor. The modified replies need not be calibrated and biased neural networks need not use this link.

Fix $0<p<1/2$ and $0<\xi<p/2$. Let the success probability returned for a signed mean $m$ be
\[
                              p-\xi(m)_+ .
\]
This can be viewed as a one-sided detector. Reversing visible singleton signs lets the decoder test the two directions separately. The all-hidden context now has probability $p$. Among site-independent threshold mechanisms that have independent uniforms on all strict subpanels and dominate $\nu$ times the independent uniform law at each site, minimize the width over both mechanism and algorithm. As before, mechanisms may use public inputs and past observations but not the hidden means.

\begin{theorem}[Cost of a biased detector]\label{thm:bias}
For polynomial $B$ and fixed $p,\xi,q,\rho$, the optimal width satisfies
\[
 \log Q_t^{\rm bias}(\nu)
         =-\log\big[a_2^b+p^{B-2}\cost_\nu(b)\big]+O(\log n).
\]
In particular, if $\nu=0$, then
\[
 \log Q_t^{\rm bias}(0)=
       \min\{b c_2,\ b c_1+(B-2)\log(1/p)\}+O(\log n).
\]
\end{theorem}

\begin{proof}
\smallhead{Converse.}
Change the success threshold of one call by $\delta$ at a single site, keeping the other $k=B-1$ probabilities fixed in $[p/2,p]$. Let $U$ be its uniform threshold variable and let $y$ index the other binary replies, with product masses $q_y$. Conditional on $U=u$, every strict subset of these replies still has the product distribution. Hence for almost every $u$,
\[
     \Pr(y\mid U=u)=q_y+\chi_y f(u),\qquad -q_+\le f(u)\le q_-,
      \quad\int_0^1 f(u)\dd u=0.
\]
Here $\chi_y=(-1)^{\#\text{failures in }y}$ and $q_\pm=\min_{\chi_y=\pm1}q_y$. Indeed summing the difference from the product law over either value of any coordinate gives zero, so adjacent entries have opposite differences. Nonnegativity gives the bounds. This is the one-interaction characterization of binary laws with independent proper marginals \cite{nat}, applied conditionally. It also covers singular uniform couplings.

Every conditional density of $U$ given $y$ is bounded above by a constant depending only on $p$. To see this, $q_+$ is the all-success probability and $q_-/q_+$ is the smallest odds of failure, between $(1-p)/p$ and $(2-p)/p$. For a pattern with at least two failures, its mass is at least $((1-p)/p)^2$ times the smallest mass of its parity. Hence its conditional density is also bounded below by $1-(p/(1-p))^2>0$. For such patterns the conditional Bernoulli squared Hellinger cost is $O_p(\delta^2)$ by the chi-squared bound. Patterns with zero or one failure have total probability at most $B p^{B-2}$. On these, the conditional density is at least $\nu$ by the independent component, giving cost $O_p(J_\nu(|\delta|))$ by the two bounds in Lemma~\ref{lem:hell}. Thus the joint cost is at most
\[
                 C_p\big(\delta^2+B p^{B-2}J_\nu(|\delta|)\big).
\]
This argument does not require a designated signal call. Summing along a path that changes each threshold in turn costs an extra factor $B$. The output link is Lipschitz, and $x^2$ is comparable to $J_1(x)$ for bounded $x$. Applying Lemma~\ref{lem:omit} at refresh levels $1$ and $\nu$ in the transcript proof proves the converse.

\smallhead{Attainment.}
One option is ordinary independent sampling, paying $\Pol(n)/a_2^b$ panels. For the other option take $k$ controls with success probability $p$. Put $L_0=p^{B-2}$, so that $q_+=pL_0$ and $q_-=(1-p)L_0$. In the nonrefresh branch set $f(u)=q_-$ for $u<p$ and $f(u)=-q_+$ otherwise. Draw $U$ uniformly, then $y$ by the conditional law above. Jitter the control uniforms independently in $[0,p)$ for successes and $[p,1]$ otherwise. This gives the requisite independent proper subpanels of uniforms, by cancellation of $f$ when any control is omitted and by its zero integral when the probe is omitted. It can be used unchanged at every site, even for inputs with different thresholds. With probability $\nu$ use independent uniforms instead.

For probe probability $p-h'$ let $A$ be the event of all control successes and probe failure. Its probability is
\[
                   L_0\big[\nu p(1-p)+(1-\nu+\nu p)h'\big].
\]
Subtract the known constant from $\ind_A$ and divide by $L_0(1-\nu+\nu p)$ to estimate $h'$. Its variance is at most $C_p(\nu+h')/L_0$, and the absolute centered value is at most $C_p/L_0$.

At any center or neighbor in Section~\ref{sec:upper}, use $+1$ and $-1$ as the two values of all visible target partners, keeping every parent product fixed. The feature types do not change. For a head whose original signed mean is $m$, the two shifts are $\xi(m)_+$ and $\xi(-m)_+$. Subtract independent estimates and divide by $\xi$ to recover an unbiased estimate of $m$. The preceding Bernstein bounds hold with effective repetition count $L_0T$, up to constants. Thus the shell algorithm costs at most $\Pol(n)/(L_0\cost_\nu(b))$. The same two-orientation argument with plain frequency estimates gives the independent option. Use whichever cost is smaller, proving the theorem.
\end{proof}

The distinction from the fair case persists even for the best choice of local dependence. When $\nu=0$ and $B$ is proportional to $b$, a constant bias can erase the entire exponential improvement. The constants are not uniform as $p\uparrow1/2$. At exact fairness all the patterns can be exceptional.

\section{Finite checks and neural networks}\label{sec:ex}

\subsection{Checking the observation law and the fitted example}
The replication package computes the distribution two ways, by propagating integer masses of latent half-bit patterns through emission matrices and by \eqref{eq:pmf}. Over a grid through $B=10$, exploiting permutation symmetry for $B\ge5$, all 90,075,816 full atom comparisons and 69,205,934 proper marginal checks agreed exactly. A separate small-signal computation confirmed the growth in \eqref{eq:ratio}. We checked the biased detector's exceptional probability and Hellinger distance by summing over the number of control failures in 512 settings through $B=65$. We also enumerated the counts of disagreements in three parent vertices for all eight nested and nonnested subsets, with $r=6,10,25$, checking the tilted estimate and all available directions of single-bit changes.

For a finite generation experiment take the four-vertex cycle with $r=8$, $h=33$, $q=0.15$ and $\rho=1/2$. The eight masks of one training word recover all 32 signs on the first seeded fit. The probability of any training error is $3.228\cdot10^{-5}$. Conditional on a correct fit, the fresh excess loss is $1.291\cdot 10^{-7}$ nats per hidden symbol on a training mask. Enumerating all 256 guesses for the clockwise parent of each target confirms the magnitude
\[
   m_a=0.7\,\frac{2^{-a}+2^{-16}}{1+2^{-16}},\qquad
                       \E m_a=0.07008865\ldots
\]
for $a$ errors. The $2^{-16}$ term belongs to the other training context.

Use a simple decoder in one round. Split calls equally among vertices, observe one replica per head, sum the signs or comparison scores, and break ties fairly. The independent method receives four fresh probes with independent guesses per four calls. Parity uses three controls and one fresh probe. For global refresh, filter using 16 fair positions in the empty vertices. A shifted grid repeats a single guess with four thresholds equally spaced modulo one from a random start. The grid does not have independent proper subpanels.

\begin{table}[ht]
\centering\small
\caption{Probability of at least one wrong sign on the fitted cycle, against total calls. Each row is a particular decoder.}
\label{tab:ring}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Mechanism & 512 & 2,048 & 4,096 & 8,192\\
\midrule
Independent & .99950 & .84149 & .32830 & .02366\\
Parity, no refresh & .99520 & .15299 & .001728 & $1.87\cdot10^{-7}$\\
Site refresh .10 & .99986 & .92615 & .51454 & .06879\\
Site refresh .50 & $>.99999$ & .99964 & .99126 & .87061\\
Global .10, filtered & .99760 & .23198 & .004369 & $1.20\cdot10^{-6}$\\
Global .50, filtered & .99995 & .80940 & .15882 & .001890\\
\midrule
Shifted grid & .12379 & $8.12\cdot10^{-8}$ & $4.12\cdot10^{-16}$ & $1.06\cdot10^{-32}$\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:ring} integrates conditional sign errors, accounting for the shared guess and any shared refresh. Clean parity and the grid use exact finite sums. The other rows use characteristic-function inversion conditional on panel histograms, averaging 16,384 histograms with a known single-sign mean as a control variate. At 4,096 calls all estimated standard errors are below $3\cdot10^{-5}$. Across 21 direct checks of 4,096 trials each, the largest absolute difference in all-sign failure was below $.010$. If the fitted decoder fails with probability $f$, resampling from its estimated signs has TV between $f(1-\beta-p_h)$ and $f$ on this fit. For the lower bound use the event that all output majorities are true. Under any wrong sign vector its probability is at most $p_h$. These experiments do not test the constants in the shell decoder or exhaust possible uses of the replicas.

\subsection{What survives in an ordinary dense predictor?}

We revisited the matched-mask network experiment of \cite{companion} with a different response interface. There are 12 units, each containing three pairs. Two pairs copy a fair bit. The third has a noiseless unknown sign. Seven views per word assign one full, one singleton and one empty pair in every unit. The aligned schedule presents the 12 unknown relations as singleton pairs together. The ordered schedule staggers this across four stages of three units, presenting earlier stages in full. Additional views match every unit's local input and target multiset exactly. The network has 72 inputs, one ReLU layer and 72 logits. Adam uses step size $.003$, 32 fresh words and all seven views per update. We used widths 24 and 128, 16 paired seeds, both schedules and steps 64, 256, 1024 and 2048. These are 64 fits and 256 checkpoints. All 3,072 isolated signed logit contrasts reproduced the prior checkpoint values exactly.

For each unknown pair expose just one sign in the entire word. Compare positive and negative values in both directions and sum the two probability contrasts to decide its relation. The decoder knows the pair locations. A sign error puts the final resampled word on disjoint support, hence TV equals any-sign error conditional on the fit. Each of the 48 signed inputs receives a budget of $K'$ calls counting controls, so a parity method has $K'/B$ signal calls per input. All panels use independent randomness across different receivers. We evaluated error by numerical convolution of the discrete score distributions, with fresh fair tie breaks. The reference using exact probabilities only needs 48 calls.

The all-hidden input can have nonzero signed mean $m_0$. With $B-1$ such controls Lemma~\ref{lem:panel}'s statistic now satisfies
\begin{align*}
  2\E D &= m-m_0^{B-1},\\
  2\E D^2&=1-mm_0^{B-1}-(1-\nu)(1-|m|)(1-|m_0|)^{B-1}.
\end{align*}
The bias term in the first line cancels in a contrast. The second moment need not be small. A diagnostic replaces the actual controls by ideal fair responses at the same cost.

\begin{table}[ht]
\centering\small
\caption{Mean TV for the width-128 networks, 64 calls per signed input. Values below $10^{-10}$ are grouped because numerical convolution has finite precision.}
\label{tab:net}
\begin{tabular}{@{}lrrr@{}}
\toprule
& \multicolumn{2}{c}{64 updates}&256 updates\\
\cmidrule(lr){2-3}\cmidrule(l){4-4}
Method & Aligned & Ordered & Ordered\\
\midrule
Independent & .34086 & .30262 & $<10^{-10}$\\
Parity $B=4$ & .27226 & .24510 & .0000329\\
Parity $B=4$, refresh .10 & .61467 & .58389 & .000109\\
Parity $B=4$, ideal fair & .13604 & .11929 & $5.21\cdot10^{-8}$\\
Parity $B=8$ & .77356 & .75231 & .01660\\
\midrule
Parity $B=2$ & .01486 & .01164 & $<10^{-10}$\\
Common uniform for each contrast & .0000272 & .0000196 & $<10^{-10}$\\
Shared shifted grid & 0 & 0 & 0\\
Exact probabilities & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{table}

At 64 updates, four-call parity reduced mean TV on ordered fits by $.05752$ with paired standard error $.00607$. At 256 updates the ordering reversed. Pairwise dependence is allowed by the last two stochastic comparison rules and by the $B=2$ constraint. Their large gains at the early checkpoint underscore the cost of requiring independence of larger subsets. The zeroes concern the listed fits and specific probes. These data do not establish a persistent advantage during training.

\subsection{Biased controls in a handwritten-digit experiment}\label{sec:digits}
This checks whether the fair-control advantage persists in a
different learned model. The sign of the variance comparison below
changes in a near-fair subset. The network probabilities vary by
input and pixel, whereas Theorem~\ref{thm:bias} fixes a one-sided
detector. These measurements test the proposed explanation without
identifying a unique cause or verifying that theorem experimentally.

For a less structured test, binarize the scikit-learn digits images at intensity eight. Fit eight width-128 ReLU denoisers on 1,347 images for 1,800 Adam updates at rate $.003$, with blank, single-pixel and randomly visible inputs. Hold out 450 images on one fixed stratified split. There is no writer-disjoint guarantee. For each fit estimate all 4,032 directed probability contrasts by exposing one of 64 pixels at a time with both possible signs. The 129 inputs include the blank image. A private simulator generates binary responses using cached network probabilities. This measures statistical cost, not latency.

To assess downstream accuracy, multiply each contrast by its source pixel's estimated variance, average both directions and project to feasible binary covariance. Shrink by a factor of $.9$ and fit the maximum mutual-information spanning tree \cite{chow}. We clip marginal probabilities to $[1/128,127/128]$. Score the normalized joint law on held-out images. All paired standard errors are across eight fit means, each averaging 24 simulations. The split is fixed throughout.

\begin{table}[ht]
\centering\small
\caption{Digit contrasts and held-out negative log likelihood in nats per image. Every method in a row uses the same marginal estimates and total calls.}
\label{tab:digits}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Calls per input& \multicolumn{2}{c}{Contrast MSE}&\multicolumn{2}{c}{Negative log likelihood}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
&Independent&Parity $B=3$&Independent&Parity $B=3$\\
\midrule
3&.084789&.339884&44.215&64.591\\
12&.021207&.084954&27.189&31.873\\
48&.005306&.021211&22.418&24.017\\
192&.001326&.005324&21.449&21.841\\
\bottomrule
\end{tabular}
\end{table}

Triples lost on both metrics at every budget and for every seed mean. At 48 calls per input their likelihood penalty was $1.599\pm .025$ nats. Over all 32,256 fit--contrast combinations, the formula above gives a ratio of summed variances of $4.003$ at equal cost. For the 365 combinations with all three teacher means within $.05$ of zero the ratio is $.404$. This subset uses privileged information and was identified after the experiment.

For comparison, at 16 calls per input, separate shifted grids for the two contexts achieved MSE $.000990$ and likelihood loss $21.424$. Sharing the shift reduced them to $.000497$ and $21.384$. The latter improvement of $.0401\pm.0068$ nats shrank to $.00053\pm.00098$ at 256 calls. A tree from exact network probabilities scored $21.148$. Direct estimation from training images scored $20.873$ with one uniform pseudocount per pair table. Improved contrast estimates address only one source of error.

\section{A way around the biased controls under a weaker constraint}

The triple experiment uses independent panels across repetitions. Suppose instead that only independence of every \emph{pair} among all the calls is required, with no independent-panel condition. Does one have to lose the usual precision of stratification? There is an elementary construction that uses no blank controls. The decoder must know which draws belong together.

\begin{proposition}[A uniform threshold estimate]\label{prop:median}
For every integer $g\ge3$ there are $3g$ pairwise independent uniform thresholds and a deterministic decoder with the following property. For every $u\in[0,1]$, the decoder given the $3g$ indicators of thresholds below $u$ returns $\widehat u$ with $|\widehat u-u|\le 1/g$ almost surely, simultaneously in $u$. The worst-case squared error rate $O(g^{-2})$ is optimal in order even among arbitrary fixed joint laws of uniform thresholds.
\end{proposition}
\begin{proof}
Form three groups of size $g$. Designate each group as exceptional with probability $1/g$, with the three designation events disjoint. With probability $1-3/g$ none is exceptional. Independently given these events, each ordinary group puts one point in each of $g$ equal bins in uniformly permuted order. An exceptional group chooses one bin uniformly for all its points. Use independent uniform jitter inside the chosen bins.

For two distinct draws in the same group the probability of any specified equal-bin pair is $(1/g)(1/g)$. For any specified distinct-bin pair it is $(1-1/g)/(g(g-1))$. Both are $1/g^2$. Across groups, individual bins are independent uniform given the designation. Jitter gives pairwise independent uniforms. At least two groups are ordinary. Their counts lie between $\lfloor gu\rfloor$ and $\lceil gu\rceil$ for every threshold. The median of the three counts divided by $g$ has the stated property.

For the lower bound compare $u=1/2$ with $u+1/(6g)$. Under identical thresholds the probability of any difference is at most $1/2$ by a union bound. On agreement couple the decoder randomness as well. The sum of the two squared errors on this event is at least half the squared parameter spacing. Taking expectations proves the lower bound.
\end{proof}

The mean of the same $3g$ observations has exactly the independent variance, by pairwise independence. The median can be biased. For independent Bernoulli draws even the best estimator has worst-case squared error of order $1/g$, by the same two-point argument with spacing a sufficiently small multiple of $1/\sqrt{g}$ and the product Hellinger bound. Using independent exceptional-group indicators already gives $O(g^{-2})$ mean squared error, since the probability of two exceptions is $O(g^{-2})$. Coordination gives a deterministic error bound on every realization. The ordinary-versus-constant bin assignment is closely related to the classical pairwise independent affine map over a finite field \cite{vadhan}. Median randomized quadrature and median randomized nets are established techniques \cite{median,pan}. We use this observation as an alternative design, without attributing novelty to either ingredient.

\begin{table}[ht]
\centering\small
\caption{Follow-up on the same digit split. Each method uses 48 draws per context, with a new simulation stream. The last column supplies all rules with the same independent blank estimates.}
\label{tab:median}
\begin{tabular}{@{}lrrr@{}}
\toprule
Rule & Contrast MSE & NLL & Matched NLL\\
\midrule
Independent mean & .005281 & 22.475 & 22.475\\
Independent median & .007506 & 23.143 & 22.686\\
Coordinated groups, mean & .005295 & 22.402 & 22.589\\
Independent exceptions, median & .001901 & 21.870 & 22.270\\
Coordinated groups, median & .000804 & 21.356 & 22.150\\
\midrule
Full stratification & .000115 & 21.192 & 22.096\\
\bottomrule
\end{tabular}
\end{table}

In the follow-up we used independent designs across positions and input contexts so any pair of complete replies is independent for the coordinated rule. We retained the previous fits, tree decoder, evaluation split and simulation counts. At 48 draws the paired NLL decrease against the independent mean was $1.119\pm .024$ nats. With common blank estimates the decrease was $.325\pm.013$ nats. The coordinated median's root mean square contrast bias was $.00429$. At nine draws, MSE was still smaller but NLL \emph{increased} by $.532\pm.202$ nats. Full stratification, which violates pairwise independence, remained a stronger benchmark at 48 draws. This follow-up was motivated by the earlier failure and uses the same test set. It is exploratory. These gains are not evidence that an unbiased average can beat its variance bound.

\section{What survives a change of interface?}\label{sec:limits}
A client who validates calls in groups smaller than a panel cannot distinguish the service from independent sampling by inspecting one such group. A client permitted to process the entire panel may have access to a different experiment. This distinction is operational when a service has to supply reusable independent subbatches to existing clients. It must be specified whether another user gets to process the full panel and whether the service can expose calibration symbols. The costs here measure calls, with all generation and postprocessing assumptions stated separately.

\subsection{When controls reveal private symbols}
Consider $B\ge2$ word queries with $n$ positions each. At a position a latent uniform symbol in $\mathbb Z/q\mathbb Z$ chooses a local answer kernel that may depend on the unknown parameter and the word. Residual draws are independent given the symbols. A control word returns the symbol at each site. A comparison service can choose any public joint law of these symbols with the prescribed uniform marginals, independent of the unknown parameter at each fixed query list and history. Panels are fresh. In the restricted service use independent sites and choose the $B$ symbols at each site uniformly subject to a zero sum. Every proper subpanel has the full independent law.
\begin{proposition}[Simulating the comparison service]\label{prop:simulate}
If the comparison service uses at most $Q$ panels per round and $t$ rounds, then for $0<\eta<1$ the restricted service can simulate the complete transcript to TV error at most $\eta$ in the same number of rounds with width
\[
          BQ\left\lceil q\log(nBtQ/\eta)\right\rceil .
\]
\end{proposition}
\begin{proof}
Sample the desired symbols in advance within a round. For each desired word slot, including repeated words separately, make $\lceil q\log(nBtQ/\eta)\rceil$ independent panels containing that word and $B-1$ controls. At each site the controls reveal the remaining symbol by the zero-sum rule. Choose the answer from the first repetition with the desired symbol there. These indices depend on the symbols alone. Independent residuals therefore give exactly the intended conditional law for selected answers. A particular site and slot misses with probability at most $(1-1/q)^{\lceil q\log(nBtQ/\eta)\rceil}$. Couple sequentially to the intended transcript up to the first miss and use the union bound. This coupling avoids conditioning an entire adaptive transcript on a history-dependent success event.
\end{proof}
The control must reveal the relevant symbol. For a failure case let one site have only two words, one returning an independent fair sign and one returning $xZ$ for unknown sign $x$ and latent fair sign $Z$. With four slots and a positive-product constraint on the four latent signs, any proper collection of predictions is independent and fair, and multiplying all four by $x$ preserves parity. Thus even adaptive use conveys nothing about $x$. An unrestricted joint law can tie the product of just the first three signs to $+1$. Their three predictions then multiply to $x$. Single-answer laws still match. The unrestricted law here breaks three-way independence.

The calibration supplement also treats noisy discrepancies via a one-column comparison. Holding the latent law fixed, change the local kernels from one hypothesis to another one column at a time. Each adjacent comparison is a postprocessing of observations with identity controls in all other columns, since those controls allow the unchanged columns to be generated from their symbols. The triangle inequality for Hellinger distance and Cauchy--Schwarz give a squared-distance bound of $B^2$ times the largest calibrated squared distance. This requires that the same latent law can be used for the calibrated calls. Revealing a coarsening of the symbol need not suffice.

\subsection{Independence order versus biased controls}
Consider $m$ Bernoulli controls at a known $p\in(0,1/2)$ and a probe at either $p$ or $p-\delta$, with $0<\delta\le p/2$. Any $k$ of the $m+1$ uniform thresholds must be independent, $2\le k\le m$. The designer knows the two alternatives, uses the same law under both given the same history, and can refresh that law for each panel. In this testing problem the \emph{Bias-Frontier} supplement gives the following rate for the optimal number $Q_*$ of panels for error $1/4$. With $w=\log(1/\delta)$ and $D$ binary KL, let
\[
 z=\min\left\{1-p,\frac{m-k}{m(1-2p)}\right\},\qquad L=mD(z\Vert 1-p).
\]
Then
\[
 \log Q_*=\min\{2w,w+L\}
       +O_p\big(\sqrt{\min\{w,L\}}+\log(m+1)\big).
\]
The panel length is essential. For example at $p=1/4$ and
$\delta=\exp(-k/5)$, taking $m=k$ gives $\log Q_*=2k/5+o(k)$,
whereas $m=2k$ gives $k/5+o(k)$.

An exact finite characterization is also available. Partition
each control threshold at $p$ and the probe threshold at $p-\delta,p$.
Take nonnegative masses on the resulting $3\cdot2^m$ cells
whose projections onto any $k$ coordinates have the product
of the indicated interval lengths. Every legal law gives such a
point. Conversely independent uniform draws inside the assigned
intervals realize every point of this polytope. Under either
hypothesis the response laws are linear in the cell masses.
For any fixed panel budget, use a decision tree with one panel
per step, actions the finitely many vertices of the polytope
and terminal labels the two hypotheses. This loses nothing.
At each history any desired cell law can be simulated by mixing
vertices, ignoring the chosen vertex if desired. This uses the
assumed freedom of the testing procedure to design fresh panels.
Apply the program of Section~\ref{sec:criterion} with point-mass
targets at the correct label. The smallest integer budget giving
value at most $1/4$ is exactly $Q_*$. This characterization need
not be computationally practical.

For the fitted graph model under the hypotheses of
Theorem~\ref{thm:bias}, with $B=m+1$, no mandatory refresh,
independent sites and $k$-wise independent thresholds per site,
use the graph comparison in the \emph{Bias-Frontier} supplement.
Its vertex count $D$ and signs per vertex $h$ are $d$ and $r$ here.
Our $h$ instead counts replicas of each pair. The comparison gives
\[
   \log Q_t=\min\{bc_2,bc_1+L\}
              +O\big(\sqrt{\min(L,b)}+\log n\big).
\]
Here constants may depend on the fixed detector, kernel and noise
parameters. This comparison also pays for finding a useful
context. It is stronger than a test at a supplied context.

Below $k/m=3p-2p^2$ by a fixed positive margin, the supplement gives $Q_*=\Theta(1/\delta)$, with constants depending on the margin and $p$. The logarithmic statement alone gives no constant-factor result at the transition. The argument compares the aggregate mass of excluded control patterns. Excluding a single word has separate precedents, including the sharper result discussed in the supplement for Chen's Theorem~3.1. For an unknown common threshold at every position, controls at known $p$ are unavailable. The growing-panel note and the \emph{Threshold-Panels} supplement treat this other problem, including limits from finite bin resolution. When frequencies of nonadaptive designs are prescribed, the additional note \emph{Fixed-frequencies} truncates each surprisal separately at the precision scale. The summation step uses the classical Stein--Weiss weak-$L^1$ inequality, as discussed in its accompanying audit.

\subsection{Why removing one shared state behaves differently for larger alphabets}
Let $K\ge2$ processors emit one symbol each from $q\ge2$ letters. Every proper subset is uniform product and processors are independent given one discrete common variable. At the last site let a private randomized channel move $\delta$ of marginal probability from $a$ to $b$, by relabeling $a$ with probability $q\delta$. Write $\pi_x$ for its original conditional law given the other sites $X=x$. In the convention $H^2(P,R)=\sum(\sqrt P-\sqrt R)^2$, the coefficient of $\delta$ in $H^2$ at zero is
\[
 g_{ab}=\Pr\{\pi_X(b)=0\mid Y_K=a\}.
\]
Indeed only the receiving entries with zero original mass contribute linearly. Positive entries change by a squared-root difference of order $\delta^2$ after squaring, at fixed law. Averaging $1-g_{ab}$ over ordered distinct pairs gives
\[
 \frac{|\operatorname{supp}P|-q^{K-1}}{(q-1)q^{K-1}},
\]
since for each $x$ the conditional mass at donors sums to one and each donor has exactly $|\operatorname{supp}\pi_x|-1$ other positive destinations.

For a uniform zero sum in $\mathbb Z/q\mathbb Z$ every proper
subset is uniform product and $g_{ab}=1$ for every distinct pair.
The law has $q^{K-1}$ equiprobable words. Each product component
supported on that sum constraint must be deterministic, since
varying just one coordinate would violate the constraint. Thus
realizing this particular law requires and suffices to have
$q^{K-1}$ common states with $(K-1)\log_2 q$ bits of entropy.
This necessity is for exact realization, not for every useful test.

For comparison, let the last marginal have arbitrary positive
masses $p_a$, and edit $a$ to $b$ with probability $\delta/p_a$.
The same linear coefficient formula holds, by conditioning on the
donor. With independent coordinates and a least probable donor
$p_a=p_{\min}$, $0<\delta\le p_{\min}/2$, rationalizing both
square-root differences gives $H^2\asymp \delta^2/p_{\min}$.
With zero conditional receiver mass on every donor context the new
cells alone contribute $\delta$ and $H^2\le2\TV=2\delta$.
Minimum token mass alone therefore cannot specify the sensitivity.

Here is a direct obstruction to extrapolating the binary result. For $q=4$, take the law uniform on tuples whose sum in $(\mathbb Z/2\mathbb Z)^2$ is zero. In the box $H^K$ for a subgroup $H$ of order two, replace its restriction by a uniform product on that box of the same total mass. Each line in the box originally had one nonzero entry and now has two half-sized entries. Every line sum is unchanged, so all required marginal laws persist. The box uses one product term in place of $2^{K-1}$ singleton terms. The common state count is therefore strictly less than $4^{K-1}$, yet the average loss of linear sensitivity is only $2^{1-K}/3$. This is a local testing construction, without a corresponding claim about generation time.

The \emph{Entropy-Frontier} supplement gives the sharp average loss at at most $q^{K-1}-1$ states. It is $1$ at $q=2$, $1/3$ at $q=3$, and $(2/q)^{K-1}/(q-1)$ for $q\ge4$. A support bound and an entropy bound impose different restrictions. Giving the local mechanism access to a dependent within-cell threshold also changes the admissible experiment. These distinctions limit any inference about larger vocabularies from Theorem~\ref{thm:latent}.

\section{Scope and closest prior work}

\smallhead{Dependence.}
The binary parity law, the one free parameter after fixing all proper independent marginals, and the continuous extension obtained by jittering cells have direct precedents \cite{nat,checker,kbt,blier}. Synergistic information studies what a collection reveals beyond forbidden subsets \cite{rosas}. Hellinger information in nonregular estimation already distinguishes first and second powers of a local shift \cite{lin}. These facts preclude a novelty claim for parity or a linear local rate in isolation. The question here is the optimal cost of a sequence of chosen statistical experiments on a learned predictor. The same dependence can help or hurt depending on which coordinates of the experiment have a common refresh.

\smallhead{Coupled sampling.}
Common random numbers \cite{crn}, antithetic gradients \cite{arms}, correlated quantization \cite{quant}, arithmetic sampling \cite{arith} and coupled language-model evaluation \cite{corvelo,luo} already exploit shared randomness. In particular, the linear cost of a rare disagreement is central in comparisons of coupled generators. Here even the largest proper subpanel has the full product law. Theorem~\ref{thm:group} also matches every complete single-site experiment. Unrestricted stratification and common uniforms are useful benchmarks precisely because the higher independence requirements can forbid them.

\smallhead{Search and adaptivity.}
Unknown centers under queries by balls \cite{balls} and generalized group testing \cite{cheng} are close to the parent-guess problem. The latter allows arbitrary pools and derives sensitivity bounds from a random response count. Here each omitted parent must still pay a mismatch penalty. The learner cannot choose a small pool and have all untested unknowns disappear from the response. Each head can also mix multiple kernels. Kernel associative memory \cite{memory} already supplies the interpolation technology. Batched kernel bandits \cite{ma} and general interactive lower bounds \cite{fan} study related decision costs. Exponential effects of adaptivity are known for statistical query learning \cite{sq}. None of these ingredients alone identifies the best shell or the closure of jointly usable contexts in this experiment.

\smallhead{Parallel generation.}
Parallel sampling by counting and autospeculation \cite{agr,anari} allow access to conditional probabilities or related numerical information. Price et al.\ \cite{price} study TV estimation in autoregressive models. Li et al.\ \cite{li} compare adaptive and randomized schedules, and Jiang et al.\ \cite{jiang} study parallel sampling with additional computation tokens. Our decoders may rewrite every proposed token and perform unrestricted private computation, but see only sampled replies. Kou and Wang's progressive exposure argument \cite[Lemma A.13]{kou} supplies the starting point of the converse. Counterfactual probes can also reveal hidden dependencies in a source \cite{kawata}. In the fitted kernel family the pair locations and training contexts are public. In Section~\ref{sec:exact} the orientations within public blocks are hidden. Tyagi's softmax retrieval analysis \cite{tyagi} studies capacity at a specified retrieval probability. The companion on training masks \cite{companion} already connected the masking schedule to a graph closure with compact kernel support. Positive tails make that obstruction disappear with exact probabilities. The present proof instead prices those tails through the observation law, handles overlapping contexts without a query factor exponential in their number, and supplies a matching nonadaptive measurement procedure in each round.
The exact-target and common-randomness results require no fitted
kernel. The graph calculation is restated here and the stochastic
bounds are proved directly.

\smallhead{What remains open.}
The fitted kernel construction specifies the representation and includes training on a sparse collection of mask types. It does not prove that rich networks trained on broad masks preserve the costly response profile. The experiments show a reason to be skeptical of that extrapolation. The polynomial factors in \eqref{eq:widthS} remain loose. Theorem~\ref{thm:last} uses a weak marginal signal calibrated to a stronger interaction. It would be useful to know which natural learning problems admit such a signal, and what other factorizations permit the necessary randomness in a deployed model. The results concern panel queries, not inference speed or asymptotic training efficiency.

\appendix
\section{A coherent fitted model with a different target}\label{sec:mix}

Section~\ref{sec:exact} concerns exact conditionals of the target itself. Sections~\ref{sec:model}--\ref{sec:bias} concern a fitted function with no joint consistency constraint. Here is a third case. A fitted joint law provides every conditional answer, but the desired output follows the original source. The distinction matters even with many adaptive rounds. The underlying observation that separated mixture components can hide large errors in their weights is established, including for masked prediction \cite{blind,cai}. We ask what the cost is for a decoder that knows the family, can probe off the distribution of training contexts, and can output any randomized function of its answers.

Use the source and majority fit from Section~\ref{sec:model}. Require at least one full parent in each training mask. Write $P_0$ for the average of $P_\theta$ over independent fair latent signs. The sign is drawn once per coordinate per word, shared across that coordinate's $h$ pairs. Let $F_{\hs}$ use the fitted sign at a uniformly chosen coordinate and draw all the others fairly. Take
\[
             Q_{\hs}=(1-w-u)P_0+u F_{\hs}+wP_{\hs},
             \qquad w=e^{-a r},\quad u=e^{-c r}
\]
for $0<a<\log 2$ and $c>0$. Thus the fitted model retains either none, one or all of its learned signs. Assume $r/\log M\to\infty$, $h$ odd and polynomial in $M$, and $h\ge C\log M$ for a sufficiently large constant. All responses are exact one-site conditional draws from $Q_{\hs}$ under local panel randomization. The target is $P_\theta$.

\begin{theorem}[Two ways of recovering a rare component]\label{thm:mixture}
The expected summed excess log loss on each training mask can be made smaller than any prescribed inverse power of $M$ by taking $C$ sufficiently large. For polynomial $t,B$ the least width to achieve TV error $1/4$ satisfies
\[
             \log Q_t=-\log\left(w+J_\nu(u/M)\right)+O(\log n).
\]
The upper bound uses only one round.
\end{theorem}
\begin{proof}
Condition on a correct fit. Under the null $P_0$ let $R_i$ be the posterior mean of latent sign $i$ given a partial input $z$, and set $L_i=1+\theta_i R_i$. The likelihood ratio for the visible data at $i$ under the fixed sign versus the null is $L_i$. Conditional on its latent signs the source is a product across coordinates, and the null sign prior is a product. Thus the overall visible likelihood ratio of the fitted model to the null is
\[
     D=1-w-u+\frac uM\sum_i L_i+w\prod_i L_i .
\]
At a hidden member with visible partner $x$ the difference from the null signed mean $\mu xR_i$ is
\begin{equation}\label{eq:rdiff}
       \mu x\theta_i(1-R_i^2)\frac{u/M+w\prod_{j\ne i}L_j}{D}.
\end{equation}
Indeed retaining sign $i$ changes the latent mean by $\theta_i-R_i$ and the corresponding visible likelihood contributes $L_i$. With no partner the mean remains zero.

\smallhead{Risk.}
For a training mask let $A=\prod_i L_i$ at a fresh visible input. The fitted posterior puts probability at least $wA/(1+u+wA)$ on the correct component because $\sum_iL_i\le2M$. Thus each hidden-site KL is at most $\log(1+(1+u)/(wA))$. Its expectation under truth is bounded by
\[
 2\sqrt{(1+u)/w}\,\E_{P_\theta}A^{-1/2}
 \le 2\sqrt{(1+u)/w}
           \left(\frac{1+(2\sqrt{q(1-q)})^h}{\sqrt{2}}\right)^r .
\]
The expectation is the affinity of the true and null visible laws. Each fully observed sign contributes at most the displayed factor by $\sqrt{x+y}\le\sqrt x+\sqrt y$ applied to the two-sign mixture and multiplication of the $h$ pair affinities. Other factors are at most one. Since at least $r$ signs are observed in full, the bound decays exponentially in $r$. On failed training add at most $n\beta\log(1/q)$ to total risk. This proves the claim.

\smallhead{Converse.}
Use a null execution that answers everything according to $P_0$. At any fixed input the $R_i$ are independent of the true parameter, and under the independent fair sign prior $\E_\theta\prod_{j\ne i} L_j=1$. Since $D\ge1-w-u\ge1/2$ eventually, \eqref{eq:rdiff}, subadditivity of $\sqrt{J_\nu}$ and $J_\nu(x)\le x$ imply
\[
                 \E_\theta J_\nu(|\Delta|)\le C_q(w+J_\nu(u/M)).
\]
All means are bounded by $\mu$. As in Section~\ref{sec:lower}, telescope along null histories and apply Lemma~\ref{lem:hell}. Under the null an output independent of $\theta$ guesses the $M$ majorities with probability $2^{-M}$. This gives the required lower bound.

\smallhead{Two decoders.}
Set every pair to singleton with visible value $+1$. All $R_i=0$ and the magnitudes are $\mu(w+u/M)$. Blank controls are fair. By Lemma~\ref{lem:panel} and Bernstein's inequality, $\Pol(n)/J_\nu(u/M)$ panels suffice for all signs.

Alternatively choose two disjoint sets of $k=\lceil\log_2(1/w)\rceil\le r$ sign coordinates. For each set in turn, enumerate every assignment of its signs as full products shared across the $h$ replicas. Use positive singletons elsewhere. Submit both lists together. For a correct guess
\[
          w\prod_i L_i=w\left(\frac{2}{1+(q/(1-q))^h}\right)^k
                       \ge (1+(q/(1-q))^h)^{-k}=1-o(1).
\]
Every exterior sign therefore has at least constant response magnitude at one guess, and the correct population sign at all guesses by \eqref{eq:rdiff}. Estimate each response by ordinary independent repetitions across panels, taking the sign of the largest estimated magnitude for each exterior coordinate. Uniform constant accuracy costs $O_q(\log(M/w))$ repetitions per guess. The two exterior sets cover all coordinates. The total is $\Pol(n)/w$ panels. Taking the better decoder and allowing for training failure proves the result.
\end{proof}

The supplementary enumeration checks 2,125,764 conditionals of a tiny fitted joint distribution by direct marginalization, with maximum absolute discrepancy below $3\cdot10^{-16}$. For $d=4$, $h=4r+1$, $q=.15$, $w=2^{-r/2}$ and $u=2^{-3r/8}$, the predicted leading base-two costs per unit $r$ are $.375$ for clean parity and $.5$ for fixed positive refresh. Numerical integration of two explicit decoders gives slopes $.3854$ and $.5168$ from $r=128$ to $192$. These are sufficient budgets, calculated without running an exponential number of trials. Sampling from the fitted law itself would be a different problem and would take at most $n$ ordinary sequential calls.

\smallhead{Three distinct statistical tasks.}
A score on a test mask measures error in a conditional distribution. A joint probability model specifies how those conditional distributions fit together across masks. A service that returns random draws also specifies their dependence across calls. In Section~\ref{sec:exact} we fixed the first two and varied only the third. In this appendix we fixed the service and changed how the learned signs enter a joint distribution. The theorem concerns extracting the training source from this model. Estimating the mixture weights themselves, drawing from a chain initialized with training data \cite{gay}, or receiving posterior probabilities would change the experiment. Reporting the oracle and the source of randomness is therefore necessary to interpret the cost.

\end{document}